\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Powerful Fibonacci, Lucas and Pell numbers, non-Wieferich primes and arithmetic counting}}
\definecolor{ink}{HTML}{16354B}
\definecolor{sea}{HTML}{00796D}
\definecolor{rust}{HTML}{B34724}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\SpanP}{\mathsf{SpanP}}
\newcommand{\mass}{\mathcal M}
\newcommand{\cost}{\mathcal C}
\newcommand{\htp}{h_{\mathrm{pr}}}

\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\note}[1]{\subsection*{#1}}
\newcommand{\HH}{\mathrm{(H)}}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\title[Powerful terms and non-Wieferich primes]{Powerful Fibonacci, Lucas and Pell numbers, non-Wieferich primes and arithmetic counting}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}

\begin{document}
\begin{abstract}
The positive powerful Fibonacci numbers are $1,8,144$, and the powerful Lucas
numbers of positive index are $1,4$. For the Pell sequence and its
half companion at positive indices the lists are $1,169$ and $1$, respectively. We prove
these classifications using the absolute spectral height theorem of
OpenAI. For coprime integers $a>b\ge1$ and $n\ge140$, both $a^n-b^n$
and $a^n+b^n$ have a simple prime divisor outside $6ab(a^2-b^2)$.
We determine all powerful repunits of length at least three in the
bases $\pm2,\ldots,\pm20$.

Every sufficiently large Fibonacci index is the rank of a
non-Wall--Sun--Sun prime. For every integer $a\ge2$ there are at
least $1.94001\log X/\log a-2^{35}$ non-Wieferich primes to base
$a$ up to $X$. The asymptotic lower coefficient
$\zeta(2)\zeta(3)/\zeta(6)$ holds uniformly for Lucas and Lehmer
pairs with the corresponding height normalization. Every progression
$1\bmod m$ contains infinitely many primes of each kind.

For a nondegenerate integral binary recurrence with both components
present, the product of simple primes outside a prescribed support
grows exponentially from index $6400L$, where $L$ measures the size
of the recurrence and the excluded support. The linear order is optimal. We list all perfect powers
up to units on that support in polynomial time. For $s$ pairwise
nonproportional solutions the cutoff for a simple prime exclusive to each
solution is also linear in $s$. For coprime Lucas and Lehmer
pairs the product of simple primitive primes is at least
$A^{\varphi(n)/100}$ for $n\ge2^{173}$, where $A$ is the larger
root modulus.

We compute valuation lattices and power counts for recurrence
products, dense rational functions and weighted factorials, including
element powers in number fields. One specialization preserves all finite Galois
covers of a fixed arithmetic open with nilpotent geometric group.
Independently of the height theorem, the bit length of one gcd of
Lucas products determines a Boolean count, a bounded histogram or
prescribed moments.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt

\vspace{-\baselineskip}
{\small\setlength{\baselineskip}{11.8pt}\tableofcontents}

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.245\textwidth}X@{}}
\toprule
\textbf{Subject} & \textbf{Result and proof}\\
\midrule
Fibonacci, Lucas and Pell numbers & Complete classifications, including Pell half companions (Theorems~\ref{thm:powerful} and \ref{thm:pell}).\\
Powers and repunits & Uniform cutoff for both signs and complete lists through base $20$ (Theorem~\ref{thm:repunit}).\\
Prescribed ranks & Uniform counts of non-Wieferich and non-Wall--Sun--Sun primes with prescribed divisibility of the rank (Theorems~\ref{thm:count} and \ref{thm:progression}).\\
One Lucas sequence & Simple primitive primes with product at least $A^{\varphi(n)/100}$ for $n\ge2^{173}$ (Theorem~\ref{thm:lucas}).\\
Arbitrary binary recurrence & A simple prime at every $n\ge6400L$, with no coprimality assumption (Theorem~\ref{thm:linear}).\\
Long weighted products & Exact power counts from finite differences, recurrences or weighted automata (Theorems~\ref{thm:window} and \ref{thm:weights}).\\
Binary indices & The full integral valuation lattice for any finite list of terms, including products and quotients (Section~\ref{sec:rows}).\\
Dense rational functions & An explicit finite cutoff and an algorithm valid on both sides of it (Theorem~\ref{thm:dense}).\\
Algebraic numbers & Simple primitive prime ideals and a polynomial algorithm for the lattice of ideal orders in variable degree (Theorem~\ref{thm:field} and Corollary~\ref{cor:ideal}).\\
Rational circuits and covers & One tuple preserves primitive divisibility and power classes. One point preserves all covers of a fixed arithmetic open with nilpotent geometric group (Theorems~\ref{thm:affine} and \ref{thm:geonil}).\\
Fixed Lucas products & The bit length of a single gcd determines a count, histogram or moments without a height estimate (Theorem~\ref{thm:fixedreceiver}).\\
Projected Boolean counts & A single product of Fibonacci numbers or Mersenne numbers, with the desired strings encoded by its distinct prime orders (Theorem~\ref{thm:span}). The gcd version is unconditional (Theorem~\ref{thm:ratio}).\\
\bottomrule
\end{tabularx}
\end{center}

\section{The rank of a simple prime}

An integer is powerful if each of its prime divisors occurs at least twice. A prime of multiplicity one at rank $n$ does more than rule out a powerful value. Its order in the residue field specifies the index, so the same prime cannot serve at another rank. We use the first fact to classify powerful terms and the second to count primes.

\begin{theorem}\label{thm:powerful}
Write $F_0=0,F_1=1$ and $L_0=2,L_1=1$, with each subsequent term the sum of the two preceding ones. For $n\ge1$,
\[
\begin{aligned}
 F_n\text{ is powerful}&\iff n\in\{1,2,6,12\},\\
 L_n\text{ is powerful}&\iff n\in\{1,3\}.
\end{aligned}
\]
\end{theorem}
The proof in Section~\ref{sec:fib} treats both signs of one unit. In these two sequences the powerful values therefore coincide with the positive perfect powers, classified by Bugeaud, Mignotte and Siksek~\cite{BMS}.

Let $P,Q$ be coprime integers with $Q\ne0$ and $\Delta=P^2-4Q\ne0$. Write $\alpha,\beta$ for the roots of $T^2-PT+Q$ and suppose that $\gamma=\alpha/\beta$ is not a root of unity. Put
\[
 U_0=0,\quad U_1=1,\quad U_{n+2}=P U_{n+1}-Q U_n,\qquad
 A=\max(|\alpha|,|\beta|).
\]
The rank of appearance $r_p$ of a prime dividing some nonzero term is the least positive $j$ with $p\mid U_j$. Write $p\parallel b$ when $v_p(b)=1$. We use natural logarithms except in bit bounds.

\begin{theorem}\label{thm:lucas}
Uniformly for all the above parameters and all integers $n\ge 2^{173}$,
\[
 \boxed{\displaystyle
 \prod_{\substack{p\nmid 6nQ\Delta\\ r_p=n,\ p\parallel U_n}}p
       \ \ge\ A^{\varphi(n)/100}.}
\]
For $U_n=a^n-b^n$ divided by $a-b$, with coprime integers $a>b\ge1$, the exponent $1/100$ holds from $n\ge 2^{36}$, and may be replaced by $1/10$ for $n\ge2^{256}$. Uniformly as $n\to\infty$, the exponents may be taken to be $.03724-o(1)$ in general and $.13173-o(1)$ for these rational roots.
\end{theorem}

In particular every sufficiently large Fibonacci index occurs as the rank of a prime $p$ with $p^2\nmid F_{p-(5/p)}$, where $(5/p)$ is the Legendre symbol. This leaves open whether any Wall--Sun--Sun prime exists. The prime obtained at one rank can coexist with other primitive primes of higher multiplicity.

\note{Comparison with earlier results}
Bilu, Hanrot and Voutier \cite{BHV} give primitive divisors for Lucas and Lehmer indices above $30$. Multiplicity is essential here. Riasat \cite[Theorem 1.1 and Remark 4.2]{R} assumes rational $abc$ and proves a density-one assertion, with an asymptotically stronger fraction of simple mass when $\varphi(n)/n$ is bounded below. His argument compares an error on the scale of $n$ with a main term on the scale of $\varphi(n)$. We obtain a fixed positive fraction for \emph{every} sufficiently large index, even when that ratio tends to zero.

\note{Height input}
We denote by $\HH$ the specialization of the absolute spectral
height theorem~\cite{H} proved in Section~\ref{sec:local}.
The two constants in the local estimates come from~\cite{B}.

\section{Two estimates for a simple prime}\label{sec:local}

Let $K$ be a number field. Normalize $v(p)=1$ at a place $v\mid p$ and put $n_v=[K_v:\Q_p]/[K:\Q]$. Let $h$ be the absolute logarithmic Weil height with the maximum norm. For $x\in K^\times$, write
\[
 Z(x)=\sum_{v\ {\rm finite}}n_v\max(0,v(x))\log p.
\]
Let $S$ be a finite set of rational primes containing $2,3$, all primes ramified in $K$, and the primes below the support of $x$. We always exclude $x=1$. Set
\begin{align*}
 \mass_S(x)&=\sum_{\substack{v\mid p,\ p\notin S\\v(1-x)=1}} n_v\log p,\\
 \lambda_p&=1+v_p(24)+\max_{v\mid p}v_p(e(K_v/\Q_p)),&
 \cost_K(S)&=1+\sum_{p\in S}\lambda_p\log p .
\end{align*}
Here $e$ denotes the ramification index. The sum in $\mass_S$ is taken in $K$, prior to taking any roots.

\begin{theorem}\label{thm:two}
If $x$ is nonrational or $x\notin[0,1]$ under some complex embedding, then
\begin{equation}\label{eq:A}
 .116\,Z(x)\ \le\ \tfrac1{12}h(x)+\tfrac14\mass_S(x)+\cost_K(S).
\end{equation}
If some conjugate of $x$ has modulus different from one, then
\begin{equation}\label{eq:B}
 .173\,\big(Z(1-x)-\mass_S(x)\big)
       \ \le\ \tfrac16 h(x)+\cost_K(S).
\end{equation}
All terminating decimals denote exact rationals.
\end{theorem}
Pineda Montoya~\cite[Sections 4.3--4.11]{PM} studies conditional
classifications in these sequences, including a Gaussian comparison
for the Pell and repunit results and a rational $abc$ argument for
an Euler product. Here the two inequalities are derived from
the spectral height theorem. We keep the ramified-place costs
explicit and check the remaining terms by prime certificates.

The progression cover of \cite{E} treats both neighbors of a rational center. We need to estimate a specified difference. The first estimate is effective when much of the height comes from finite zeros. The second covers units whose conjugates stay away from the unit circle. The small positive difference $.173-1/6$ is essential.

\subsection{Specializing the spectral height theorem}

We apply the theorem on unrestricted weights for nonrational marks
\cite[Theorem~3.3]{H}, using the isolated layers and the estimate
for separating the slots \cite[Lemma~2.4 and (2.7)]{H}.
We use the normalization of~\cite[Sections~3--5]{B}.
For $\zeta=e^{2\pi i/3}$ take
\[
 L(u)=(1-u,\zeta-\zeta^2u),\quad P_u=[L(u)],\quad
 G=\frac2{\sqrt3}\begin{pmatrix}1&1/2\\1/2&1\end{pmatrix}.
\]
For projective rows use the norm with Gram matrix $G$ at infinity and the maximum norm elsewhere, giving height $\htp$. For $\omega^6=1$ all six $P_\omega$ are rational. They have heights $S_0=\frac12\log(2/\sqrt3)$ for $\omega^3=1$ and $S_1=S_0+\frac12\log3$ for $\omega^3=-1$. In either case choose a primitive integral representative and complete it to a unimodular pair $a,b$. Write $P_u=[a+sb]$ locally in a chart with $s$ integral.

At every finite place of a common Galois extension fix a rational flag, a weight $w\ge0$ in units of $\log p$, and bounds $v(s)\ge c\ge0$, $v(\partial s)\ge d$, $d\le c$. All weights and bounds have finite support. The coefficient $\partial$ is the first-order difference between the algebraic and multiplicative lifts in Fontaine's ring, with generator $\xi=p-[p^\flat]$ as in \cite{H}. We use just the product rule for compatible lifts and the polynomial rule in \cite[Section 4]{B}. For $a(z)$ equal to one of the profiles
\[
 D=2{\bf1}_{[1,2)}+{\bf1}_{[2,5)},\qquad X=2{\bf1}_{[1,4)}
\]
put $R=\int a(z)\,dz/z^2$, respectively $13/10$ and $3/2$. With $I_0=0$ set
\[
 I_1(t)=\min(t/2,c-t/2),\qquad I_2(t)=\min(t,d,2c-t).
\]
When $P_u$ is nonrational, the input we use is
\begin{equation}\label{eq:H}
 g_v=\frac{\int I_{a(z)}(zw)\,dz/z^2-S_jw}{R},\qquad
 \sum_v n_v g_v\log p\le\htp(P_u)+\Phi_a,\qquad \Phi_a\le0 .
\end{equation}
To obtain this formula, take the determinant-one square root of $G$ for the real transformation in~\cite{H} and use weights $w\log p$. Apply the isolated-layer estimate to each frequency. In separating the slots one must restore half the \emph{entire} scalar contact on the right. After division by $R$ this term and the archimedean terms are precisely the upper correction in \cite[(4.3)]{B}. At weight zero any integral chart is allowed. Using positive reflection sign throughout gives $\Phi_D<-.256040$ and $\Phi_X<-.31891$ in \cite[(4.4)]{B}. Both flag heights are positive, so the lower cutoff on the flag charge is inactive. The mark is constant across the frequencies. The symbols $D,X$ here specify only the profiles, independent of the covers below.

The following lower bounds follow by integrating the two minima, with weights shown in the two middle columns. They are also the relevant rows of the weight table in \cite[Section 5]{B}.
\begin{center}\small
\begin{tabular}{@{}ccrrrr@{}}
\toprule
Profile & $(c,d)$ & $w_0$ & $w_1$ & $g_0$ exceeds & $g_1$ exceeds\\\midrule
$X$ & $(1,1)$ & .48 & .37 & .30977 & .15530\\
$D$ & $(1,1)$ & .50 & .34 & .29349 & .107545\\
$D$ & $(2,1)$ & .77 & .58 & .487962 & .204498\\
\bottomrule
\end{tabular}
\end{center}
On each linear piece the antiderivative for $(az+b)/z^2$ is $a\log z-b/z$. Each minimum is superadditive in $(c,d,w)$, so the gains can be added at a fixed flag. A loss of $\lambda$ in $d$ decreases the lower bound by at most $\lambda/2$ on $X$ and $5\lambda/13$ on $D$, by the measure of the order-two slots divided by $R$.

\subsection{The cost at a ramified prime}

In a local field of ramification index $e$ an integral nonzero $s$ satisfies
\begin{equation}\label{eq:local}
 v(\partial s)\ge v(s)-1-v_p(e).
\end{equation}
To see this, choose a uniformizer $\pi$ over the maximal unramified subfield and let $f$ be its Eisenstein polynomial. The polynomial rule for a relation $F(t)=0$ on integral arguments says that $\sum F_i(t)\partial t_i$ is integral. It follows by lifting the equation modulo $\xi^2$ and dividing the error of its multiplicative lifts by $\xi$. Separability on reduction gives integrality of $\partial$ on unramified integers. Thus $v(\partial\pi)\ge-v(f'(\pi))$. The nonzero derivative terms have distinct valuations modulo one, so the leading term gives $v(f'(\pi))\le v_p(e)+(e-1)/e$. Expressing an integral unit as a polynomial in $\pi$ gives the same lower bound for its derivative as for $\pi$. Factor $s$ as a power of $\pi$ times a unit and use the logarithmic product rule. Changing compatible roots changes $\partial s$ by an element of $s\mathcal O_{\mathbb C_p}$, so \eqref{eq:local} is intrinsic. In an unramified extension we retain the stronger integrality bound for units.

In either cover below the field needed at one place is obtained by adjoining $\zeta$, at most one square root, then a sixth root. Since the sixth roots of unity are then present, the relative ramification index divides $24$. We can use $\lambda_p$ in \eqref{eq:local} even after embedding this small field in a Galois closure. The derivative of the local coordinate is computed in the small field.

\subsection{Contacts and heights}

Away from $3$ the determinant of the change of coordinates is a unit. For a unit $u$ at any prime, the contact with $P_\omega$ is at least $v(u-\omega)-\frac12{\bf1}_{p=3}$. Indeed the determinant is $(\zeta-\zeta^2)(\omega-u)$ and each row has common order at most $v(\zeta-\zeta^2)$. For a closest sixth root $\omega$,
\[
 v(u-\omega)\ge v(u^6-1)-v(6).
\]
For each other root $\eta$, closeness implies $v(u-\eta)\le v(\omega-\eta)$, and the latter orders sum to $v(6)$. When the lower bound on the contact is positive it equals or underestimates $v(s)$ in the flag chart. When we only use zero contact and zero weight, we may swap the coordinate axes to use an integral chart.

Orthogonality of the two coefficient rows in the metric $G$ gives
\[
 \htp(P_u)\le h(u)+\tfrac14\log3+\tfrac12\log2 .
\]
If $P_u$ is rational, inversion of the coordinate change gives $u\in\Q(\zeta)$ with $\bar u=1/u$. Thus $|u|=1$ at every complex embedding.

\begin{proof}[Proof of \eqref{eq:A}]
Use the degree-twelve map
\[
 x=-\frac{(u^6-1)^2}{4u^6},\qquad 1-x=\frac{(u^6+1)^2}{4u^6}.
\]
If $P_u$ were rational, $x$ would be rational in $[0,1]$. Put $y=u^6$. As $y+y^{-1}=2-4x$, comparison at each place gives $2h(y)\le h(2-4x)+\log2\le h(x)+\log12$. At a finite place where $|y|\ne1$ the larger of $y,y^{-1}$ determines the sum, and at infinity its modulus is at most $1+|y+y^{-1}|$. Therefore $\htp(P_u)< h(x)/12+1$.

Average \eqref{eq:H} with profile $X$ over the twelve roots. At $p\in S$ and $m=v(x)>0$, $u$ is a unit and $v(u^6-1)=m/2+v(2)$. The contact is at least
$c=(m/2-\frac32{\bf1}_{p=3})_+$. The roots form two orbits under multiplication by sixth roots of unity. Choose a closest root in each orbit equivariantly, so each flag occurs twice. With $d=c-\lambda_p$ the first row of the table scaled by $c$ gives mean gain at least
\[
 .232535\,c-\lambda_p/2\ \ge\ .116\,m-\lambda_p.
\]
When $c=0$ the same estimate follows by zero weight. If $m\le0$ at $p\in S$, an integral chart and zero weight give at least $-\lambda_p/2$.

At $p\notin S$ the element $x$ is an unramified unit. If $1-x$ is a unit as well, the quadratic for $y$ and the sixth root are unramified by simple-root lifting, giving gain at least zero. If $b=v(1-x)>0$, then $u$ has depth $b/2$ from a twelfth root $\eta$ with $\eta^6=-1$. These roots are unramified and distinct modulo $p$. The extension is tame, so \eqref{eq:local} applied to $u-\eta$ gives derivative order at least $b/2-1$. In an integral chart the denominator is a unit, and the polynomial rule transfers the bound $\min(0,b/2-1)$ to the coordinate derivative. The mean loss is at most $1/4$ when $b=1$, and zero when $b\ge2$. Summation proves \eqref{eq:A}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:B}]
Use $u^6=x$ and average with profile $D$. The conjugate condition rules out rational marks and the height is at most $h(x)/6+1$. At $p\notin S$ all the roots are unramified units. When $m=v(1-x)\ge2$, each has contact $m$ at a different flag and $d\ge m-1$. The two $D$ rows give mean gain at least
\[
 \frac{.487962+.204498}{2}+(m-2)\frac{.29349+.107545}{2}
       \ \ge\ .173\,m .
\]
At $m=0,1$ use zero weight. At $p\in S$ and $m>0$ the contact is at least $c=(m-{\bf1}_{p=2}-\frac32{\bf1}_{p=3})_+$. The mean gain is at least $.2005175c-5\lambda_p/13\ge .173m-\lambda_p$, by the same equivariant assignment. At $m\le0$ use zero weight and \eqref{eq:local}. Summing in \eqref{eq:H} proves the claim.
\end{proof}

\section{Powerful terms and repunits}\label{sec:fib}
\begin{proof}[Proof of Theorem~\ref{thm:powerful}]
Put $a=(1+\sqrt5)/2$, $\gamma=-a^2$ and $h=\log a$. Take $x=\gamma^n$ for $F_n$ and $x=-\gamma^n$ for $L_n$. Both are units of height $nh$. By the two Binet formulas, at finite places $m=v(1-x)$ is the order of the term, increased by $1/2$ at $5$ in the Fibonacci case. Also
\[
 Z(1-x)=nh+\log|1\pm a^{-2n}|\ge nh-.001\qquad(n\ge700).
\]
Suppose the term is powerful. In the proof of~\eqref{eq:B} the mean gain away from $2,3,5$ is at least $.173m$. To use the small margin $.173-1/6$, we estimate the other three primes before rounding the height and conductor errors.

For $m>0$ the field generated locally by $\sqrt5,\zeta$ and a root $u^6=x$ has ramification index prime to $p$ at each of these three primes. At $5$ this follows from the degrees. At $2$ the element $x$ is a square. Indeed for odd $n$ in the Fibonacci case $4\nmid F_n$ by the recurrence modulo $4$, and for even $n$ in the Lucas case $4\nmid L_n$ by the same check. These cases with $m>0$ contradict powerfulness. In the other cases $x=a^{2n}$, so only cube roots and unramified roots of unity are needed. At $3$ we have $m\ge2$. Since $v_3(\gamma^4-1)=1$ and $\gamma$ has order four modulo $3$, the relation $\gamma^{2n}\equiv1\pmod9$ forces $3\mid n$. Thus $x$ is a cube and only square roots and $\zeta$ are needed.

Write $b_2=1,b_3=3/2,b_5=0$. As in the proof of~\eqref{eq:B} the contact is at least $c=(m-b_p)_+$. Taking $d=c-1$ in~\eqref{eq:local} and averaging the two flag types gives
\[
 \overline g_p\ge .2005175c-5/13\ge .173m-.173b_p-5/13 .
\]
Here and below the average includes the six choices of $u$. For $c=0$ use weight zero. The bound holds also for $m=0$. At $5$ use~\eqref{eq:local}. At $2,3$, $1-u$ is a unit, and the product rule gives $v(\partial u)\ge-1$ from $u^6=x$, since $x$ is unramified there. The relation $\zeta^2+\zeta+1=0$ gives $v(\partial\zeta)\ge-1/2$. Apply the polynomial rule to $(1-u)s=\zeta-\zeta^2u$ to obtain $d=-1$ at zero weight.

Using the unrounded height bound and $\Phi_D<-.256040$ in~\eqref{eq:H} now gives
\[
\begin{aligned}
 (.173-1/6)nh
 &\le .000173+\tfrac14\log3+\tfrac12\log2-.256040
       +\sum_{p=2,3,5}(.173b_p+5/13)\log p\\
 &<2.079 .
\end{aligned}
\]
At $n=700$ the left side exceeds $2.13$.

For $1\le n<700$ the check is independent of the height argument.
Among the two lists of terms, the stated indices give $1,1,8,144$
and $1,4$. For each of the other $695$ Fibonacci and $697$ Lucas
terms $T$ the accompanying \texttt{check-primes.py} proves
\[
 q\text{ prime},\qquad T\bmod q=0,\qquad T\bmod q^2\ne0
\]
for one divisor $q$. Try primes below $50000$, then $T$ itself.
For the remaining $144$ cases the file \texttt{cofactors.log}
gives an integer $c$. Check $c\mid T$ and use $q=T/c$.
The cofactors were computed using candidate divisors from
\cite{fibtable}, looking at index $2n$ for $L_n$ since
$F_{2n}=F_nL_n$. Each primality check uses the proving routine
\texttt{fmpz.is\_prime()} of python-flint 0.9.0. The verification
requires no external table.

\end{proof}

\subsection{Pell numbers and their half companions}

\begin{theorem}\label{thm:pell}
Let $P_0=0,P_1=1$ and $R_0=R_1=1$, with both sequences satisfying
$u_{n+2}=2u_{n+1}+u_n$. For $n\ge1$,
\[
 P_n\text{ is powerful}\iff n=1,7,\qquad
 R_n\text{ is powerful}\iff n=1 .
\]
Thus $P_nR_n$ is powerful only at $n=1$ among positive indices.
\end{theorem}
\begin{proof}
Write $a=1+\sqrt2$, $h=\log a$ and $\gamma=-a^2$. Since
$a^n=R_n+\sqrt2P_n$, we have
$R_n^2-2P_n^2=(-1)^n$. In particular $R_n$ is odd and coprime to
$P_n$. Also $P_{2k}=2P_kR_k$. Hence a powerful $P_{2k}$ would
force a powerful $R_k$. It suffices to treat every $R_n$ and the
odd-indexed $P_n$, since $P_2=2$.

Use $x=-\gamma^n$ for $R_n$ and $x=\gamma^n$ for $P_n$. As above,
$h(x)=nh$ and $Z(1-x)\ge nh-.001$ for $n\ge236$.
At odd primes $m=v(1-x)$ equals the order of the term.
At $2$ it is $1$ for $R_n$ and $3/2$ for odd-indexed $P_n$.
Suppose the term is powerful. Outside $2,3$ we retain the gain
$.173m$. At $3$ the loss from this target is at most
$.173\cdot3/2+5/13$, just as in the Fibonacci proof.
Indeed $\gamma$ has order four modulo $3$ and
$\gamma^4-1=576+408\sqrt2$ has order one there. Thus $m>0$
again implies $3\mid n$, making $x$ a cube.

At $2$ use zero weight. The polynomial rule on $(\sqrt2)^2=2$
gives $v(\partial\sqrt2)\ge-3/2$, since $\partial 2$ is integral.
Thus $v(\partial a)\ge-3/2$ and $v(\partial x)\ge-1/2$
by the even power $2n$ and the integrality for the sign.
From $u^6=x$ we get $v(\partial u)\ge-3/2$.
The row $L(u)$ is primitive at $2$ and $\zeta$ is unramified.
Dividing by a unit coordinate gives $d=-3/2$ as a valid derivative
bound. The loss from the target is at most
$.173\cdot3/2+15/26$.

At infinity the two orthogonal coefficient rows have squared norm
$\sqrt3$, and $|u|=a^{\pm n/3}$. Consequently
\[
 \htp(P_u)\le nh/6+\tfrac14\log3+
              \tfrac12\log(1+a^{-2n/3}).
\]
For $n\ge236$, inserting the gains into~\eqref{eq:H} gives
\[
\begin{aligned}
 (.173-1/6)nh &\le .000173+\tfrac14\log3+.001-.256040\\
 &\quad+(.173\cdot3/2+5/13)\log3
       +(.173\cdot3/2+15/26)\log2<1.31 .
\end{aligned}
\]
The left side exceeds $1.31$ at $236$.
For the $118$ odd Pell indices and $235$ companion indices below
$236$, the same prime check, now with \texttt{other-divisors.log},
leaves $P_1=R_1=1$ and $P_7=169$. The norm identity proves the
product assertion.
\end{proof}

\subsection{Both signs and repunits}

\begin{theorem}\label{thm:repunit}
For coprime integers $a>b\ge1$, $n\ge140$ and either sign,
\[
 \prod_{\substack{p\nmid6ab(a^2-b^2)\\p\parallel a^n\pm b^n}}p
 \ge a^{n/2000}.
\]
In particular any powerful homogeneous repunit
$|(a^n-(\pm b)^n)/(a\mp b)|$ has length at most $139$.
For $2\le a\le20$ and $n\ge3$ the only powerful value among
$a^n\pm1$ is $2^3+1=9$. In the same range the complete lists for
repunits are
\[
\begin{aligned}
 (a^n-1)/(a-1)&:\quad (a,n)=(3,5),(7,4),(18,3),\\
 (a^n-(-1)^n)/(a+1)&:\quad (a,n)=(19,3).
\end{aligned}
\]
Their respective values are $121,400,343$ and $343$.
\end{theorem}
\begin{proof}
Use $x=\pm(a/b)^n$ in the proof of~\eqref{eq:A} and keep the
individual losses. Write $r(c)$ for the product of distinct primes
above three dividing $c$ and let $B$ denote the product in the
theorem with the corresponding sign. We claim
\begin{equation}\label{eq:two-sign-cost}
 \tfrac14\log B\ge .0329 n\log a-3.18
       -\tfrac12\log r(ab)-\tfrac14\log r(a^2-b^2).
\end{equation}
Indeed $Z(x)=h(x)=n\log a$. Each prime dividing $ab$ costs at
most $\lambda_p/2$ in the profile $X$ proof, with
$\lambda_p=1+v_p(24)$ over $\Q$. For primes $p>3$ dividing
$a^2-b^2$ use the unramified-unit calculation there: only a
simple zero of $1-x$ can cost anything, and it costs at most
$1/4$. At $2,3$ the total losses are at most $2\log2+\log3$,
including the zero-contact cases. The archimedean allowance is
$1+\Phi_X<1-.31891$. The sum of these three constants is below
$3.18$, and $.1162675-1/12>.0329$.

For $a\ge4$ the two radical terms sum to at most $1.5\log a$.
For $a=2$ they vanish, and for $a=3$ their sum is at most
$\tfrac14\log5$. Substitution at $n=140$ proves the asserted
exponent. The same primes survive either indicated division.

For $b=1$ and $2\le a\le20$, only lengths satisfying
\[
 .0329 n\log a\le3.18+\tfrac12\log r(a)
                       +\tfrac14\log r(a^2-1)
\]
require inspection. Starting at length three this gives $4660$
tests across the four expressions. For each term outside the lists,
\texttt{check-primes.py} verifies one prime of multiplicity one.
The displayed exceptional values are powers.
\end{proof}

The Nagell--Ljunggren equation concerns the special case in which
the repunit is a perfect power. For signed bases Wang~\cite{Wang}
gives the perfect-power classification from the spectral estimates.
Pham~\cite{Pham} excludes powerful ordinary repunits of length at
least twelve under the cited spectral inequalities. The interest of
\eqref{eq:two-sign-cost} here is its uniform lower bound for a
product of simple primes for \emph{two} coprime inputs and either
sign, after removing all primes of both linear factors. In the
finite base range above, even allowing different exponents on the
prime divisors adds no values to the perfect-power list.

\section{Separating the ranks}\label{sec:rank}

Order the roots so that $|\alpha|\ge|\beta|$. Put $h_0=\log A$. At every finite place the roots are integral and at least one is a unit, since a common prime would divide $P,Q$. Thus $h(\gamma)=h_0$. In all cases $h_0\ge\frac12\log2$. This follows from $|Q|\ge2$ unless $Q=\pm1$. For $Q=1$ the nondegenerate cases have $|P|\ge3$ and for $Q=-1$ they have $|P|\ge1$, giving the asserted bound. If $\gamma$ is rational, then the roots are rational integers since $P\ne0$ and $Z(\gamma)=h_0$. For irrational $\gamma$ the conjugation interchanges the roots, and $Z(\gamma)=\frac12\log|Q|$. In particular $Z(\gamma)=h_0$ for complex conjugate roots.

Choose $n=md$ with $m\ge 6$. For each primitive $d$-th root $\xi$ take
\[
 K=\Q(\alpha,\beta,\mu_d),\qquad x_\xi=\gamma^m/\xi,\quad
 S=\{p:p\mid 6nQ\Delta\},\quad H=mh_0.
\]
Here $\mu_d$ denotes all $d$-th roots of unity. The conductor contribution is bounded by
\begin{equation}\label{eq:K}
 \cost_K(S)\le 1+\log(6n|Q\Delta|)+\log(48d)
             <9+4h_0+2\log n=:C_n .
\end{equation}
Indeed away from $p$ the roots of unity of prime-to-$p$ order give an unramified extension at $p$. The $p$-part contributes ramification index dividing $\varphi(p^{v_p(d)})$ if $p\mid d$. Adjoining the quadratic field adds at most a factor two. Also $|\Delta|\le4A^2$ and $|Q|\le A^2$.

\begin{lemma}\label{lem:masstwist}
For each $\xi$ one has
$\mass_S(x_\xi)\ge .036 H-7C_n$.
For rational roots with $|\alpha|>|\beta|$, one may use $.130 H-4C_n$.
\end{lemma}
\begin{proof}
If $Z(\gamma)\ge .8h_0$, use \eqref{eq:A}. A rational $x_\xi$ in $(0,1)$ can be inverted first. In that case $Z(x_\xi^{-1})=H$ and the mass is unchanged. The coefficient $4(.116\cdot .8-1/12)$ exceeds $.036$. For rational roots $Z(\gamma)=h_0$ gives the second assertion.

Otherwise the roots are real irrational conjugates and
$\log|\gamma|=2(h_0-Z(\gamma))>.4h_0$. At each embedding the modulus of $x_\xi$ is at least $2$ or at most $1/2$, since $m\ge6$. At infinity $|1-x_\xi|\ge\max(1,|x_\xi|)/2$ and the finite poles of $1-x_\xi$ and $x_\xi$ agree. The product formula gives $Z(1-x_\xi)\ge H-\log2$. Now apply \eqref{eq:B} and use $1-1/(6\cdot .173)>.036$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[rounded corners,fill=ink!4,draw=ink!35] (0,0) rectangle (14,3.9);
\node[align=left,text=ink,anchor=west] at (.28,3.48) {\textbf{Example}\quad $n=210$, $d=6$, $m=35$.\qquad A prime passes the first test if $\ord(\bar\gamma^{35})=6$.};
\foreach \x/\r/\a/\b/\col in {1.95/6/1/1/rust,5.32/30/5/1/rust,8.68/42/1/7/rust,12.04/210/5/7/sea}{
 \draw[fill=white,draw=\col,rounded corners] (\x-1.43,1.16) rectangle (\x+1.43,2.97);
 \node[text=\col] at (\x,2.53) {\large $r_p=\r$};
 \node at (\x,2.04) {$6\cdot \a\cdot \b$};}
\node[text=rust] at (1.95,1.52) {$r_p\mid 42,30$};
\node[text=rust] at (5.32,1.52) {$r_p\mid 30$};
\node[text=rust] at (8.68,1.52) {$r_p\mid 42$};
\node[text=sea] at (12.04,1.52) {\bfseries full rank};
\node[align=left,anchor=west,text=ink] at (.28,.61) {The tests with $m/5$ and $m/7$ cover the first three boxes. Each costs one smaller height.};
\end{tikzpicture}
\caption{The order calculation, illustrated at a small index. The union bound allows a prime to be discarded twice. No estimate on the prime mass at $210$ is used.}\label{fig:ranks}
\end{figure}

For $p\notin S$ the order of $\gamma$ in the residue field equals $r_p$ by the Binet identity $U_j=(\alpha^j-\beta^j)/(\alpha-\beta)$. Changing the place can invert $\gamma$ and preserves its order. If $v(1-x_\xi)=1$, then the reduction of $\gamma^m$ has order $d$. Moreover, $v(1-\gamma^n)=1$ since $p\nmid d$, so $p\parallel U_n$.

At any fixed place the reductions of the primitive roots are distinct. If the order of $\bar\gamma^m$ is $d$, exactly one of the $\xi$ matches it. Consequently the \emph{sum} over all primitive $\xi$ counts a good rational prime once, because $\sum_{v\mid p}n_v=1$. No disjointness of fields is required.

Let $\mathcal L=\{\ell:\ell\text{ prime},\ \ell\mid m,\ \ell\nmid d\}$. If $r_p\mid n$ and $r_p/\gcd(r_p,m)=d$, then $r_p$ has the full order of $n$ at every prime dividing $d$. Hence when $r_p<n$, there exists $\ell\in\mathcal L$ with $r_p\mid n/\ell$. At a matching place the reduction of $\gamma^{m/\ell}$ is then a $d$-th root whose $\ell$-th power is $\bar\xi$. It must equal the reduction of the unique $\xi'$ in $\mu_d$ with $(\xi')^\ell=\xi$. For this $\ell$, the cost per $\xi$ is bounded by
\[
 Z(1-\gamma^{m/\ell}/\xi')\le (m/\ell)h_0+\log2 .
\]
Indeed $K$ is unramified outside $S$, so every match costs at least one full order. Subtracting the sum of these upper bounds proves the following useful finite test.
\begin{proposition}\label{prop:test}
Write $\mathcal M_n$ for the logarithm of the product in Theorem~\ref{thm:lucas}. For any $n=md$ with $m\ge6$,
\[
 \frac{\mathcal M_n}{\varphi(d)}\ \ge\
 \left(.036-\sum_{\ell\in\mathcal L}\frac1\ell\right)mh_0
              -7C_n-|\mathcal L|\log2 .
\]
For rational roots as in Lemma~\ref{lem:masstwist} one may use $.130$ and $4C_n$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:lucas}]
Two refinements of Proposition~\ref{prop:test} matter at smaller
indices. If $d$ is squarefree its cyclotomic field is tame at every
prime. The last term $\log(48d)$ of~\eqref{eq:K} can be replaced
by $\log48$, so we can use $9+4h_0+\log n$ for $C_n$.
Also the table in Section~\ref{sec:local} permits $.1162675$ in
\eqref{eq:A} and $.173115$ in \eqref{eq:B}. Indeed the first
number is half the mean of the first row and the second is half
the mean of the last row. All inequalities absorbing exceptional
places still hold, since the coefficients of the losses are
unchanged and the bounded contact corrections fit in the same
$\lambda_p$. As
\[
 4(.8\cdot .1162675-1/12)>.03724,\qquad
 1-1/(6\cdot .173115)>.03724,
\]
we may use $.03724$ in the general test, and
$4(.1162675-1/12)>.13173$ for rational roots.

Delete the three largest prime factors at least $127$ from
$\rad(n)$, or all such factors if fewer, and let the remainder be
$d$. Then $m=n/d$. In either case, for $n\ge2^{173}$,
\begin{equation}\label{eq:loss-tame}
 \sum_{\ell\in\mathcal L}\frac1\ell+
 \frac{7(10+6h_0+\log n)+3\log2}{mh_0}<.027 .
\end{equation}
To verify this, if fewer than three are deleted, then
$d\le\prod_{p<127}p<2^{155}$ and $m>2^{18}$. Bound the
reciprocal sum by $2/127$ and $\log n$ by $\log m+155\log2$.
Use $h_0\ge(\log2)/2$ throughout.

If three were deleted and $b$
is the smallest, $m\ge b^3$ and $\log d\le2b$.
The latter follows from $\sum_{p\le v}\log p\le 2v$ by induction.
For $v=2j+1$ the primes strictly between $j+1$ and $2j+2$
divide $\binom{2j+1}{j}$, and
$2(j+1)+(2j+1)\log2\le2(2j+1)$ for $j\ge2$.
Even $v>2$ adds no prime. Use
$\log n/m\le\log m/m+2b/m$ and evaluate at $b=127,m=127^3$,
with $\sum1/\ell\le3/127$.
In all cases $\varphi(n)\le m\varphi(d)$.

For rational roots at $n\ge 2^{256}$ delete the four largest primes
above $160$, or all if fewer. Their reciprocal sum is below $.025$.
If fewer than four are deleted, $d<2^{205}$ and $m>2^{51}$.
Otherwise $m\ge b^4$ for the least deleted prime $b>160$ and
$\log d\le2b$. The remaining loss $(4C_n+4\log2)/(mh_0)$ is below
$.001$ in both cases. This proves the exponent $.1$.

Finally, for the asymptotic estimates delete the three largest
primes above $\sqrt{\log n}$, or all such primes if fewer.
The reciprocal sum tends to zero. In the first case
$m>(\log n)^{3/2}$, and in the second
$m\ge n\exp(-2\sqrt{\log n})$. The remaining loss tends uniformly
to zero since $h_0\ge(\log2)/2$.
\end{proof}

For $p\nmid 2Q\Delta$, Frobenius fixes or exchanges the roots, so $r_p\mid p-(\Delta/p)$. The quotient is prime to $p$. Raising $\gamma^{r_p}$ to that quotient preserves order one in the difference from one. This proves the assertion on Fibonacci primes after Theorem~\ref{thm:lucas}. Taking $\gamma=a$ with $a\ge2$ gives non-Wieferich primes of \emph{each prescribed sufficiently large order} to base $a$.

\note{Lehmer numbers}
The first bound in Theorem~\ref{thm:lucas} holds with the same constants for all Lehmer pairs. Here $L=(\alpha+\beta)^2$ and $Q=\alpha\beta$ are coprime nonzero integers, $\alpha/\beta$ is not torsion, and the terms are $(\alpha^n-\beta^n)/(\alpha-\beta)$ for odd $n$ and $(\alpha^n-\beta^n)/(\alpha^2-\beta^2)$ for even $n$. Exclude $6nQL(L-4Q)$ in the product. These terms are integers by symmetry and parity. Multiplying both roots by $i$ if necessary changes terms only by signs and makes $L>0$.

Indeed $\gamma+\gamma^{-1}=L/Q-2$, so the ratio has degree at most two and its field is unramified outside $2L(L-4Q)$. The roots are algebraic integers. At each finite place one of them is a unit by coprimality, and each conjugate pair is obtained by permutation and a common sign. Thus $h(\gamma)=\log A$ as before. For irrational $\gamma$ the two finite zero masses of $\gamma$ and its inverse agree, giving $Z(\gamma)=(\log|Q|)/2$. For rational $\gamma$ oriented to have modulus greater than one, $Z(\gamma)=h(\gamma)$. The lower bound $h(\gamma)\ge(\log2)/2$ still holds. When $|Q|=1$, the nondegenerate cases have $L\ge5$ for $Q=1$ and $L\ge1$ for $Q=-1$. All denominator factors in the two term formulas are units at good primes. The rank calculation therefore applies unchanged, using $10+6h_0+\log n$ in place of $C_n$ for squarefree $d$, working in $\Q(\gamma,\mu_d)$, since $|L|,|L-4Q|\le4A^2$. This is the allowance already made in~\eqref{eq:loss-tame}.

\note{A shorter bound for integer bases}
For $a>b\ge1$ coprime use the rational test with $h_0\ge\log2$
and $C_n=9+4h_0+\log n$. Delete the three largest prime factors
above $19$ from $\rad(n)$, or all of them if fewer.
For $n\ge2^{36}$, and already for $n\ge2^{34}$ if $105\nmid n$, the total loss
\[
 \sum_{\ell\in\mathcal L}1/\ell+
 (4C_n+3\log2)/(mh_0)
\]
is below $.121$. Indeed, with three deletions and smallest deleted
prime $23$, take $m\ge23\cdot29\cdot31$ and $d\le9699690$,
the product of the primes through $19$. Bound the reciprocal sum by
$1/23+1/29+1/31$. For smallest deleted prime $b_0\ge29$, that
sum is below $.094$ and
$\log n/m\le\log m/m+2/(31\cdot37)$ with
$m\ge29\cdot31\cdot37$. With fewer than three deletions the reciprocal sum
is at most $1/23+1/29$ and $d\le9699690$. If $105\nmid n$,
at least one of $3,5,7$ is missing, so $d\le9699690/3$.
Thus in either range $m\ge 3\cdot 2^{34}/9699690$.
Substitute this lower bound into the decreasing expression
obtained from $\log n\le\log m+\log9699690$. The improved
coefficient $.13173$ therefore gives the exponent $.01$.

\begin{theorem}[Non-Wieferich primes]\label{thm:count}
For every integer $a\ge2$ let $M_a(X)$ count odd primes $p\le X$ not dividing $a$ with $p^2\nmid a^{p-1}-1$. Put $Y=\log X/\log a$. For $X\ge2$,
\[
 M_a(X)\ge 1.94001\,Y-2^{35},
 \qquad
 \liminf_{Y\to\infty}\ \inf_{a\ge2}\frac{M_a(a^Y)}Y
 \ \ge\ \prod_p\left(1+\frac1{p(p-1)}\right)=\frac{\zeta(2)\zeta(3)}{\zeta(6)}.
\]
\end{theorem}
Silverman~\cite{Silverman} obtained a lower bound of order $\log X$ for each fixed base under $abc$. The progression bound $.119Y-11$ of \cite{E} is useful earlier.

\begin{proof}The prime chosen at rank $n$ divides $\Phi_n(a)$, with $\Phi_n$ the cyclotomic polynomial. M\"obius inversion gives $|\log\Phi_n(a)-\varphi(n)\log a|\le\sum_{j\ge1}-\log(1-2^{-j})<2$. Thus each rank with $\varphi(n)\le Y-3$ above the stated
cutoffs gives a distinct prime. At most $2^{34}+2^{36}/105$
initial indices need to be discarded.

For a finite prime set $S$, it suffices to count the integers
$n$ with $n\prod_{p\mid n,\ p\in S}(1-1/p)\le Y-3$.
For $Y\ge3$ prescribe the subset of $S$ dividing $n$. For each
pattern the cutoff is fixed, and inclusion-exclusion gives a main
term equal to the cutoff times the density. Each floor costs at
most one, so the count is at least
\[
 (Y-3)\prod_{p\in S}\left(1+\frac1{p(p-1)}\right)-3^{|S|}.
\]
Taking $Y$ to infinity first proves the asserted uniform lower
limit. The local factor is $(1-p^{-6})/((1-p^{-2})(1-p^{-3}))$.

For the finite bound use the $25$ primes through $97$. Retain
only patterns of size $j\le10$ and truncate inclusion-exclusion on
the absent primes at the largest odd integer at most $11-j$.
Bonferroni gives a lower bound for every pattern. Put
\[
 H(u,v)=\prod_{p\le97}\left(1+\frac u{p-1}-\frac vp\right),
 \quad I=\{(j,k):0\le j\le10,\ 0\le k\le 11-j-(j\bmod2)\}.
\]
A required prime contributes $1/(p-1)$ after scaling the cutoff,
and an inclusion-exclusion prime contributes $-1/p$. Direct
multiplication in $\Q[u,v]$ gives
\[
 \sum_{(j,k)\in I}[u^jv^k]H>1.94001,\qquad
 \sum_{(j,k)\in I}\binom{25}j\binom{25-j}k=9309260451.
\]
The second sum bounds the floor errors. Together with the discarded
ranks and the shift by three the cost is less than $2^{35}$.
For $Y<3$ the bound is trivial. The same limiting coefficient
for each fixed base follows by the finite-set argument from
the density-one theorem of \cite{R} under rational $abc$.
The uniformity here comes from the bound on the first rank.

\end{proof}

\begin{theorem}[Prescribed divisibility of the rank]\label{thm:progression}
For any Lucas or Lehmer pair above let $N_b(X)$ count good primes $p\le X$ with $b\mid r_p$ and $p\parallel U_{r_p}$, using the Lehmer term in that case. For each fixed positive integer $b$,
\[
 \liminf_{Y\to\infty}\ \inf_{\rm pairs}\frac{N_b(A^Y)}Y
 \ \ge\ \frac{1}{\varphi(b)}
 \prod_{p\nmid b}\left(1+\frac1{p(p-1)}\right).
\]
For integer bases the primes are $1\bmod b$. For Fibonacci numbers they are non-Wall--Sun--Sun primes. If $5\mid b$, they too are $1\bmod b$. In particular every progression $1\bmod m$ contains infinitely many such primes, by taking $b=\lcm(5,m)$.
\end{theorem}
\begin{proof}
We need a uniform upper estimate even when the two roots have the same modulus. For $|z|\le1$ apply the maximum modulus principle on $|z|=1+1/n$. On that circle $1/n\le |1-z^j|\le 1+e$ for $1\le j\le n$. Thus for $n>1$,
\[
 \log|\Phi_n(\alpha,\beta)|\le \varphi(n)\log A+\tau(n)\log(4n),
\]
where the polynomial is homogeneous and $\tau$ counts divisors. This value before taking absolute values and logarithms is integral, up to sign, by symmetry and even degree for $n>2$. Every good prime at rank $n$ divides it. The error is $o(n)$ uniformly and $\log A\ge(\log2)/2$.

Write $n=bk$ and retain a finite set $S$ of primes outside $b$. Count the $k$ satisfying
\[
 k\prod_{p\in S,\ p\mid k}(1-1/p)\le (1-\epsilon)Y/\varphi(b).
\]
For fixed $b,S,\epsilon$ we have $n=O(Y)$ and $\varphi(n)\le(1-\epsilon)Y$, so every such rank above the uniform cutoff contributes a distinct prime for large $Y$. The preceding divisor-pattern count gives the stated bound on letting $Y$ tend to infinity, then enlarging $S$ and sending $\epsilon$ to zero. Frobenius gives the congruences. In the Fibonacci case $p\equiv-1\pmod5$ would force $(5/p)=1$ by reciprocity, contradicting $5\mid r_p\mid p-1$ in that residue class.
\end{proof}

\section{From individual terms to simultaneous counts}\label{sec:rows}

For a tuple $Y=(Y_1,\ldots,Y_b)$ of nonzero rationals and a finite set of excluded primes $T$, define
\[
 \mathcal R_T(Y)=\sum_{p\notin T}\Z\,(v_p(Y_i))_{i=1}^b .
\]
Absolute values allow signs to be ignored. Write $\mathcal U_T$ for the rational numbers having no prime support outside $T$. If a matrix $W$ generates the row lattice, then for every integer $q\ge2$,
\[
 \prod_i |Y_i|^{(Bz+c)_i}\in\mathcal U_T(\Q^\times)^q
 \quad\Longleftrightarrow\quad WBz=-Wc\pmod q.
\]
Stack any number of tests sharing $z\in(\Z/q)^a$. For the resulting system $Mz=t$, let $s_i$ be its $r$ nonzero Smith entries. Consistency means the transformed target is divisible modulo $q$ by the respective $\gcd(s_i,q)$, and zero beyond $r$. The count is then
\begin{equation}\label{eq:smith}
 q^{a-r}\prod_{i=1}^r\gcd(q,s_i).
\end{equation}
Equivalently form the lattice of columns of $[M\mid q I]$ in $\Z^b$ with $b$ now the number of equations. Its index $J$ is the product of the nonzero Hermite diagonal entries. Test membership of $t$ and return $q^aJ/q^b$ if consistent. This version needs neither a factorization of $q$ nor the Smith multipliers.

\note{Lucas products}
Given $P,Q$ and distinct positive binary indices $n_i$, take $T=\varnothing$. Every index $n_i\ge2^{173}$ has a prime row with a one at that index and zeros on all earlier indices in increasing order. Descending elimination gives all corresponding unit rows. What remains is the lattice for the smaller terms, extended by zeros. This is an equality of integral lattices since one may subtract the large coordinates from every prime row. For labels $Y_j=\prod_i |U_{n_i}|^{a_{ij}}$, multiply the generating matrix on the right by $(a_{ij})$. Equal indices can first be merged.

This gives deterministic polynomial bit complexity in the parameters, binary indices and exponent matrices. The finite expansion bound is absolute and very large. In practice Proposition~\ref{prop:test} certifies individual indices well below it. For any certified index, its prime can also affect larger indices divisible by it. Descending elimination applies directly to a certified suffix. For an arbitrary selection one can use the certified rows as units when no retained larger index is a multiple, or use the full suffix rule with expansion up to the last uncertified index.

\note{Small explicit rational products}
The following elementary procedure will be used on every expansion branch. Refine the explicit numerator and denominator bases by gcd into pairwise coprime integers $D_j>1$, recording exponents. For two overlapping distinct entries replace them by their gcd and the two quotients, removing ones and merging repeats. The product of the entries decreases by a factor at least two. Remove excluded support by repeatedly dividing by the gcd with the integer specifying $T$. For each remaining $D_j$ find its largest perfect-power exponent $e_j$ by integer roots up to its bit length. If $E$ is the recorded exponent matrix, the rows $e_j E_{j,*}$ generate the prime lattice by B\'ezout's identity. Keeping $e_j$ matters for arbitrary composite moduli. All operations have polynomial bit cost, also when the original product exponents are binary.

\section{Dense rational functions at one compact product}\label{sec:dense}

\begin{theorem}\label{thm:dense}
Let $X$ be a nonzero rational given as a product of explicit rational bases to signed binary powers. Give any finite list of dense rational functions in one variable over $\Q$, and a finite excluded support $T$ given by one positive integer. One can determine zeros and poles at $X$ and compute the full integral lattice $\mathcal R_T$ on the remaining labels in deterministic polynomial bit time. Further compact rational products and arbitrary binary multiplicative combinations may be included. The output works simultaneously for every $q$ in \eqref{eq:smith}.
\end{theorem}

\begin{proof}
Normalize the functions in $\Q(t)$, recording identically zero labels. By ordinary rational polynomial factorization \cite{LLL} write the remaining functions as
\[
       f_i(t)=c_i t^{b_i}\prod_j F_j(t)^{a_{ji}},
\]
where $F_j\in\Z[t]$ are distinct primitive irreducibles of positive degree with nonzero constant term. Put $F=\prod_j F_j$. When $F=1$ the preceding gcd calculation suffices. Otherwise set $D=\deg F$. Form a positive integer $R_*$ divisible by $6$, the integer encoding $T$, all numerator and denominator bases including the $c_i$ and auxiliary products, the leading and constant coefficients of $F$ and its discriminant. Taking their absolute product suffices.

Let $B$ be the bit length of $R_*$, $L$ an upper bound for every root height $h(\theta)/\log 2$ of $F$, and put
\begin{equation}\label{eq:cut}
 K_*=2+(1+\lceil\log_2(24D)\rceil)B,\qquad
 h_2(X):=h(X)/\log2>8L+32K_* .
\end{equation}
One may take the bit length of the coefficient $1$-norm of $F$ for $L$, by the Mahler measure bound. All these bounds are polynomial in the dense description. In fact the next argument applies to any squarefree product $F$ of the displayed kind before factoring it.

Suppose \eqref{eq:cut} holds. For a root $\theta$ of $F_j$, choose $t=X$ if $|X|\ge1$, and $t=X^{-1}$ otherwise. Replace $\theta$ by $\theta^{-1}$ as well in the latter case, writing $\theta'$ for the oriented root. Let $x=t/\theta'$ in $K=\Q(\theta)$ and $S$ be the primes dividing $R_*$. All its required primes belong to $S$. Outside $S$ the roots are integral units with distinct reductions, and simple-root lifting gives unramified extensions. Moreover
\[
 \cost_K(S)/\log2\le K_*,\qquad
 Z(x)\ge h(X)-h(\theta),\qquad h(x)\le h(X)+h(\theta).
\]
For $Z$, use $Z(t)=h(t)$ and subtract at most the finite zeros of $\theta'$. If $x$ is rational and in $(0,1)$ use $x^{-1}$, which has the same simple-prime mass and $Z(x^{-1})=h(x)$. The value $1$ is excluded by the height bound. By \eqref{eq:A},
\begin{equation}\label{eq:simple}
 \mass_S(x)\ge .130\,h(X)-.798\,h(\theta)-4\cost_K(S)>0 .
\end{equation}
Here $4(.116-1/12)>.130$ and $4(.116+1/12)<.798$. At a good place with order one, $X-\theta$ has order one as well. Since the other roots have distinct reductions and the leading coefficient is a unit, the rational prime below it divides $F_j(X)$ exactly once and no other $F_i(X)$. This gives the row $a_{j,*}$ with zeros at auxiliary columns. Subtract all such factor contributions from each prime row. The remaining lattice is precisely the one for $c_i X^{b_i}$ and the auxiliary products outside $T$, computed by gcd. In particular all base primes outside $T$ are retained.

To test the cutoff, first form coprime bases for $X$ without removing any support. An exponent exceeding the cutoff in absolute value implies the height test. Otherwise compute the reduced product explicitly, which now has polynomial bit length. If the cutoff fails, ordinary rational evaluation and the small-product procedure finish the calculation, with poles and zeros removed separately. This proves the theorem.
\end{proof}

\begin{corollary}\label{cor:time}
For $X(n)=\prod b_i^{g_i(n)}$ with fixed positive rational bases and dense integer exponent polynomials, one obtains a polynomial matrix for the full row lattice of the fixed rational functions outside an explicit polynomial-size list of nonnegative integer times. At every exception the full result is computable. One list works for all moduli.
\end{corollary}
\begin{proof}
Use a fixed coprime refinement of the bases and constants. For any nonconstant exponent $g$ of a refined base greater than one, $h_2(X(n))\ge |g(n)|$. List the nonnegative integer roots of $g(n)=j$ for all integers $|j|\le 8L+32K_*$. There are polynomially many and their bit lengths are polynomial by the elementary root bound. Use Theorem~\ref{thm:dense} at each candidate. Elsewhere the factor rows are fixed and the residual exponent rows are polynomial. If all refined exponents are constant, the product is constant and one evaluation suffices.
\end{proof}

\section{Primitive prime ideals in growing degree}\label{sec:ideal}

The rank argument does not need a quadratic equation. Let $\gamma\ne0$ be algebraic of degree $D$, not a root of unity. Write $K_0=\Q(\gamma)$, let $f$ be its primitive integral minimal polynomial with leading coefficient $a>0$, and let $W\ge1$ be an integer. Exclude the rational primes dividing
\[
                    R_0=6 W a f(0)\operatorname{disc}(f).
\]
Write $J_n$ for the product of the prime ideals $\mathfrak p$ of $K_0$ over $p\nmid n R_0$ at which $\gamma$ has residue order $n$ and $\ord_{\mathfrak p}(\gamma^n-1)=1$. The order here is the usual integral ideal valuation.

\begin{theorem}\label{thm:field}
For each fixed $\epsilon>0$ there is an effective $C_\epsilon$ independent of the number field and the element such that
\[
 n\ge C_\epsilon(D+\log(2W))^{3+\epsilon}
 \quad\Longrightarrow\quad
       \frac{\log N_{K_0/\Q} J_n}{D}
           \ \ge\ .036\,\varphi(n) h(\gamma).
\]
In particular this gives simple primitive prime ideals at every sufficiently large index, uniformly even for elements of arbitrarily large height.
\end{theorem}

\begin{proof}
Put $h=h(\gamma)$, $b=D+\log(2W)$, and fix $\eta>0$, to be chosen small in terms of $\epsilon$. The lower bound of Voutier \cite{V} gives $1/h\ll_\eta D^{1+\eta}$, using $1/h=O(1)$ for degrees at most two. For $n=md$ use $K=K_0(\mu_d)$, $S=\{p:p\mid nR_0\}$ and $x_\xi=\gamma^m/\xi$ as in Section~\ref{sec:rank}. Outside $S$, $K$ is unramified and $\gamma$ is a unit. Uniformly in $d\mid n$,
\[
        \cost_K(S)\ll_\eta b^{3+2\eta}h\log(2n).
\]
Indeed the log of the coefficient norm of $f$ is at most $D(h+\log 2)$ by the root product. The resultant determinant bounds $\log|R_0|$ by $O(D^2(1+h)+\log(2W))$. The $p$-part of the absolute ramification index above $p$ costs at most $\log D+v_p(d)\log p$ in the sum defining $\cost_K(S)$, by first adjoining the prime-to-$p$ roots of unity. Multiply the log of $|nR_0|$ by $1+\log D/\log 2$, add $1+\log(24d)$ and use the height lower bound.

If all complex conjugates of $\gamma$ have modulus one, then $Z(x_\xi)=mh$ and $x_\xi$ cannot be rational. Apply \eqref{eq:A}. In every other case \eqref{eq:B} is available. We claim that
\[
       Z(1-x_\xi)\ \ge\ mh-O_\eta(D^{3+2\eta}h\log(2n)).
\]
For each complex embedding write $t$ for the image of $\gamma$ and $z$ for the image of $x_\xi$. The only possible large loss in comparing $|1-z|$ with $\max(1,|z|)$ occurs when $|1-z|<1/2$. In this case $d\log z=n\log t-2k\log(-1)$ with principal logarithms and $|2k|\le 2n$. This form is nonzero. The complex linear forms estimate of Baker and W\"ustholz \cite{BW} bounds its negative log modulus above by
\[
 O\left(D^4\log(4D)\,(h+\pi/D)(\pi/D)\log(2n)\right).
\]
Indeed the two modified heights are bounded by $h+\pi/D$ and $\pi/D$, since $|\log |t||\le Dh$. For $k=0$ the same bound follows directly from $|t-1|\ge \exp(-D(h+\log 2))$ and the exponential series when $|\log t|\le1$. Now $|\log z|\le2|1-z|$. Absorb $\log(2d)$ by the lower bound on $h$. The product formula gives the claim since $1-x_\xi$ and $x_\xi$ have the same finite poles. In particular no field of degree growing with $\varphi(d)$ was used in the logarithmic estimate.

In either case, with $c=1-1/(6\cdot .173)>.036$,
\[
             \mass_S(x_\xi)\ge c\,mh-O_\eta(b^{3+2\eta}h\log(2n)).
\]
For each prime ideal of $K_0$ that survives the rank test the weights of the places above it sum to its residue degree divided by $D$, since $p$ is unramified. Thus summing over $\xi$ and discarding the smaller ranks as before gives
\[
 \frac{\log N_{K_0/\Q} J_n}{D\varphi(d)mh}
 \ \ge\ c-\sum_{\ell\in\mathcal L}\frac1\ell
               -O_\eta\left(\frac{b^{3+2\eta}\log(2n)}m\right).
\]
The term $|\mathcal L|\log2$ is included in the error.

For large $n$ take $y=(\log n)/\sqrt{\log\log n}$ and $d=\prod_{\ell\mid n,\,\ell\le y}\ell$ over primes. The elementary Chebyshev bound gives $\log d=O(y)$, so $m=n^{1-o(1)}$. Also $\sum_{\ell\in\mathcal L}1/\ell\le(\log n)/(y\log y)=o(1)$. Take $2\eta<\epsilon$. Under the displayed size condition the error tends uniformly to zero as $n$ increases. All the estimates are effective. Finally $m\varphi(d)\ge\varphi(n)$.
\end{proof}

\begin{corollary}\label{cor:ideal}
By $\HH$, given dense $f$, $W$ and positive binary indices $n_i$, the integral lattice of prime ideal orders of the list $(\gamma^{n_i}-1)_i$ away from $R_0$ can be computed in deterministic polynomial bit time with variable $D$. The same holds for simultaneous counts of fractional ideal powers with binary modulus and affine exponent tests.
\end{corollary}

\begin{proof}
Take $\epsilon=1$ and eliminate the suffix above the bound by the simple primitive rows. For the remaining polynomially bounded indices work in the order $R=\Z[a\gamma]$, maximal and unramified away from $R_0$ by the discriminant formula. Form the integral principal ideals of $(a\gamma)^{n_i}-a^{n_i}$ by multiplication matrices. Remove the excluded support of each ideal $I$ by replacing it by $I+zR$, where $z$ is $[R:I]$ with all factors dividing $R_0$ removed by repeated gcd. At a good prime the local index annihilates the quotient. At an excluded prime $z$ is a unit.

Refine these ideals into a coprime basis just as for integers, using sum for gcd and the ideal quotient for division. Every ideal here is invertible since it is the unit ideal locally at the excluded primes. Record the exponents during refinement, merging equal ideals. The product of the indices falls by a factor at least two at each genuine split. All indices have polynomial bit length, and sums and ideal quotients are ordinary integer lattice computations. Explicitly, to compute $(I:G)$ require multiplication by each basis vector of $G$ to land in $I$. These are integral conditions on rational linear forms, computable by Hermite form and duality.

For a surviving basis ideal $B$, compute the Smith entries of its inclusion in $R$. At an unramified prime $p$ the additive $p$-part of $R/B$ is a sum of cyclic groups of orders $p^{\ord_{\mathfrak p}B}$, each repeated the residue degree of $\mathfrak p\mid p$ when its order is positive. Thus the gcd of all the positive prime ideal orders of $B$ is exactly the gcd of the greatest perfect-power exponents of its nonunit Smith entries. Multiply the recorded row by this gcd as in Section~\ref{sec:rows}. This gives the full integral lattice without factoring the index. Formula~\eqref{eq:smith} finishes the proof. The tests ask whether a fractional ideal is a $q$th power in the ideal group away from $R_0$. A power test on field elements would also involve principality and units.
\end{proof}

\section{One substitution for all bounded circuits}\label{sec:univ}

For a family $f$ of nonzero functions in $\Q(t_1,\ldots,t_r)$, let $\mathcal R(f)$ be the integral lattice of orders along irreducible polynomials and of prime orders on the rational contents. Use primitive integral factors, unique up to signs. This lattice describes absolute powers modulo signs by unique factorization.

\begin{theorem}\label{thm:univ}
Given $s\ge2$ in unary, one can write, in deterministic polynomial time, a tuple of $s$ positive integers by division-free straight-line programs. At this same tuple every rational circuit of binary description length at most $s$ in at most $s$ variables, with valid function-field divisions, has valid divisions and retains its zero status. Simultaneously for any list $f$ of its nonzero outputs or outputs of different such circuits,
\[
                 \mathcal R_{\varnothing}(f(z))=\mathcal R(f).
\]
In particular the map preserves and detects \emph{all} multiplicative power relations modulo signs for all integer moduli, with arbitrary subsequent integer exponent vectors.
\end{theorem}

\begin{proof}
Use binary arithmetic gates, with each constant written explicitly in binary and at least one bit per gate. Use ordered variables from a fixed alphabet of $s$ symbols. There are fewer than $2^{s+1}$ binary descriptions. At every gate of each eligible circuit, clear fractions recursively. Both integral polynomials have total degree at most $2^s$ and logarithm to base two of their coefficient $1$-norm at most $(s+1)2^s$ when nonzero. Each step at most doubles the degree and sends the latter bound $h$ to at most $2h+1$. Thus the product of all nonzero gate numerators and denominators has degree and log norm at most $D=2^{6(s+1)}$. This product is used only in the proof.

The absolute content of this product has log size at most $D$. All primitive integral nonconstant factors together have degree at most $D$, counted with multiplicity. For every subproduct of these factors the log norm is at most $H=(D+1)^{s+2}$. Indeed substitute $t_i=T^{(D+1)^{i-1}}$. There is no collision within any such product, and the resulting full univariate polynomial has degree less than $(D+1)^s$. The coefficient $1$-norm of an integral divisor of a univariate integer polynomial is bounded by twice to the power of its degree times the original norm. This follows by multiplying $1+|\theta|$ over the roots and using multiplicativity of Mahler measure.

Put
\[
 M=2^{100(s+2)^3},\qquad d_i=2^{M^i}-1,\qquad
                    z_i=d_i\,2^{M^{s+i}}\quad(1\le i\le s).
\]
Binary powering needs only polynomially many gates. A pure power of two in every coordinate would already identify many multiplicative characters. The factors $d_i$ separate the coordinate orders.

First, each $d_i$ has a simple prime outside $6$, the content and the earlier $d_k$. Apply \eqref{eq:A} over $\Q$ to $2^{M^i}$ with this excluded support. The simple mass in bits is at least
\[
 .130 M^i-4\left(10+D+\sum_{k<i} M^k\right)>0 .
\]
The prime rows thus obtained on the coordinates have triangular matrix with diagonal one. Their orders on noncoordinate factors may still be nonzero.

For each $j$ let $G_j$ be the product, once each, of all distinct noncoordinate factors with highest variable $t_j$. Skip empty levels. In the polynomial ring over the earlier variables, the leading and constant coefficients in $t_j$ and the discriminant are nonzero. Indeed each factor is primitive over that ring, and distinct factors stay coprime over its fraction field. The degree in $t_j$ is positive. At the earlier $z_i$ all three polynomials remain nonzero.

Here are details of the last assertion and the size estimates for applying \eqref{eq:cut}. Use $U=100(D+1)^4(H+1)$ and $b_i=\log_2 z_i\le2M^{s+i}$. Each of the three polynomials has degree and log norm at most $U$. For the discriminant use its universal expression as the Sylvester determinant divided by the leading coefficient, cancelling that variable in the universal polynomial before substitution. There are at most $(2D)!$ determinant terms with coefficients of magnitude at most $D^{2D}$. These estimates also apply to the original polynomial products. Upon evaluation at coordinates below $i$, coefficient slices of any such polynomial have log norm at most $U(1+\sum_{k<i} b_k)$. This is smaller than $M^{s+i}-1$, since $M>2^{20}U^3(s+1)^3$. Induction on the highest variable now proves nonvanishing. A nonzero leading integer coefficient has magnitude at least one and dominates the lower terms at $z_i$.

At level $j$ include in the excluded integer the content, $6$, all $d_i$, the evaluated products from earlier levels and the three evaluated polynomials just considered. Its bit length and the log norm of the specialized $G_j$ are bounded by
\[
 B_j=10(s+1)U\left(1+\sum_i M^i+\sum_{i<j} b_i\right).
\]
Using $1+\sum_i M^i+\sum_{i<j} b_i\le 7M^{s+j-1}$ in \eqref{eq:cut}, the required height is strictly smaller than $M^{s+j}$. The specialized $G_j$ is squarefree. For each of its original factors choose a root of that specialized factor and use the proof of \eqref{eq:simple}. It yields a simple prime of that value which avoids every other factor at this level, the earlier levels, the content and all coordinates.

Order the columns by coordinates first and then by increasing highest variable. The selected rows on these columns are triangular with diagonal one and vanish on the content primes. They generate every coordinate and noncoordinate unit vector. Removing their contributions leaves precisely the prime rows of the contents. Conversely the order of each specialized output at every prime is the corresponding linear combination of these formal rows. This proves the equality. Nonvanishing applied also to the cleared denominators proves the gate assertions.
\end{proof}

The specialization has polynomial description length. Reading the lattice of an unrestricted \emph{integer circuit} at its output is a further computation. Theorem~\ref{thm:dense} performs that computation for its stated input model. Theorem~\ref{thm:univ} instead reduces simultaneous function-field tests to ground tests without a generic point, an eventual threshold or a choice of modulus. Including bounded rational constants in the source allows power classes to be compared with those constants as well.

\section{A single integer for projected counting}\label{sec:span}

For an integer $W>0$ consider the set of different positive orders
\[
         \mathcal V(W)=\{v_p(W):p\text{ prime},\ p\mid W\}.
\]
A prime with a given order may be one of many. We count each order once. A projected model count is the number of strings $x$ such that there exists $y$ with $C(x,y)=1$. The class of these functions is $\SpanP$, by the distinct-output definition \cite{KST}.

\begin{theorem}\label{thm:span}
Take either $V_n=F_n$ or $V_n=2^n-1$. For a deterministic choice of distinct odd primes $q_0,\ldots,q_t$ specified below, put $N=\prod_{i=0}^t q_i$. Given nonnegative integer weights $a_i$ and a power of two $L>\sum_{i=1}^t a_i$, set
\[
 W=V_N^L\prod_{i=1}^t V_{N/q_i}^{a_i}.
\]
Then
\begin{equation}\label{eq:cube}
 \mathcal V(W)\cap[L,2L)
      =L+\left\{\sum_{i=1}^t a_i x_i:x\in\{0,1\}^t\right\}.
\end{equation}
On this prescribed family, counting the distinct orders in an input subinterval of $[L,2L)$ is $\SpanP$-complete by parsimonious reductions, even for a dyadically aligned interval of power-of-two length. The product has a polynomial-size division-free arithmetic circuit. Its prime divisors need never be listed.
\end{theorem}

\begin{proof}
Take the first $t+1$ primes in $(B,2B)$, starting with $B=10^5(t+1)$ and doubling until there are enough. The prime number theorem gives polynomial bit cost for this sieve, since $B$ is polynomial in $t$ and only finitely many initial sizes can need doubling. If $r\mid N$ is divisible by $q_0$, then $r>10^5$ and $\sum_{p\mid r}1/p<10^{-5}$. Proposition~\ref{prop:test} at $m=r,d=1$ gives a simple primitive prime for $V_r$. Indeed $|\mathcal L|\le\log_2 r$, $h_0\ge(\log 2)/2$ and
\[
  (.036-10^{-5})r h_0>7(9+4h_0+2\log r)+\log r
\]
already at $r=10^5$ and thereafter by differentiation. The two sequences have $(P,Q)=(1,-1),(3,2)$.

No prime dividing $N$ divides $V_N$. If $p\mid N$ did, its rank would divide $p\pm1$ and $N$. Any nontrivial odd common divisor would have a prime factor $>B$ dividing the even integer $p\pm1\le2B$, which is impossible. Rank one cannot occur. The primes $2,3,5$ cause no exceptions. For Fibonacci numbers their ranks are $3,4,5$, and for $2^n-1$ the prime $2$ never occurs and $3,5$ have ranks $2,4$.

For $p\mid V_N$ write $e=v_p(V_N)$. At every divisor $j\mid N$ its valuation is $e$ if $r_p\mid j$, and zero otherwise. Indeed raising $\gamma^j$ to $N/j$ preserves the positive valuation of $\gamma^j-1$ since $p\nmid N$. All primes occurring in $W$ divide $V_N$, by the same rank rule. Consequently
\[
 v_p(W)= e\left(L+\sum_i a_i{\bf1}_{r_p\mid N/q_i}\right).
\]
The interval $[L,2L)$ selects $e=1$. To realize a word $x$ choose a simple primitive prime at rank $q_0\prod_{x_i=0}q_i$. This proves \eqref{eq:cube}. The argument only requires a simple prime at these finitely many ranks and the stated elementary coprimality conditions.

For completeness, convert a verifier to a 3-CNF by introducing the gate variables under existential quantification. Suppose $k$ of its variables are projected. Use one decimal digit per variable and per clause. Give each variable two items for its truth values, each with a one in its own digit and the number of satisfied literal occurrences it contributes in each clause digit. Give each clause two further items of values one and two in its own digit. The target $T$ has variable digits one and clause digits four. No digit can carry, even if all items are chosen. Thus a subset of that sum chooses one value per variable and satisfies every clause, and every satisfying assignment has a unique choice of slack items.

Multiply the item weights by $2^k$. Add $2^j$ to the true item of projected variable $j$, numbered from zero, and let the resulting weights be the $a_i$. The low part never carries. Choose $L$ a power of two greater than both $\sum a_i$ and $2^k(T+1)$. Then
\[
 \mathcal V(W)\cap[L+2^k T,L+2^k(T+1))
   =\{L+2^kT+\operatorname{code}(x):\exists y,\ C(x,y)=1\}.
\]
This is a bijection of distinct outputs even if many hidden assignments work. Conversely, by \eqref{eq:cube} an output can be verified by guessing a subset. This proves membership for the prescribed representation with its weights and interval. Binary matrix powering computes each Fibonacci term, and ordinary binary powering computes the product.
\end{proof}

\note{What the linear computation retains}
For $t\ge1$ every index of the displayed list contains $q_0$, hence each term has a simple primitive prime. Its integral valuation lattice is the full lattice by descending elimination. Therefore for another explicit exponent matrix, even with all these factors shared, \eqref{eq:smith} gives the number of assignments satisfying arbitrary simultaneous linear power conditions. In the same representation, asking which distinct order values occur already realizes every projected count. This separates two requests made of the same arithmetic object. It gives no polynomial-time evaluation of the unrestricted interval count.

\section{Projected counts and divisibility without height estimates}

The common factor $e$ in the preceding proof can be removed by observing a pair of numbers. Keep the same canonical $q_i,N,V,W$, and put $B_0=V_N$. For every $p\mid B_0$ write $e_p=v_p(B_0)$. All the following statements are unconditional.

\begin{theorem}\label{thm:ratio}
For every $p\mid B_0$ form $\sigma_p=v_p(W)/e_p$. These quotients are integers and
\[
 \{\sigma_p:p\mid B_0\}= L+\left\{\sum_{i=1}^t a_i x_i:x\in\{0,1\}^t\right\}.
\]
Write $D_k=\gcd(W,B_0^k)$ for $k\ge0$. At each $k\ge1$,
\[
 \boxed{\displaystyle
       \frac{D_k^2}{D_{k-1}D_{k+1}}=\prod_{\sigma_p=k}p^{e_p}.}
\]
Counting the integers $k$ in the input interval of Theorem~\ref{thm:span} for which $D_k^2>D_{k-1}D_{k+1}$ is $\SpanP$-complete by parsimonious reductions.
\end{theorem}
\begin{proof}
The rank rule in the proof of Theorem~\ref{thm:span} is elementary. To realize each word it now suffices to choose a primitive divisor of $V_{q_0\prod_{x_i=0}q_i}$, which exists by \cite{BHV} since the index exceeds $30$. At $p$ the order of $D_k$ is $e_p\min(k,\sigma_p)$. Twice this value minus its two neighbors is $e_p$ at $\sigma_p$ and zero elsewhere. The same projected encoding and the same subset witness complete both directions of the reduction.
\end{proof}

Repeated exponents therefore disappear by an integer gcd identity. Each nonempty output gives an entire prime-power divisor of $B_0$, and these divisors are pairwise coprime. Their sizes need not be equal. We count their nonempty indices, so their sizes play no role.

\begin{theorem}\label{thm:graph}
Let $G$ be a simple graph on $t$ labelled vertices. In either sequence the independence number is the least nonnegative integer $k$ satisfying
\begin{equation}\label{eq:graph}
       \prod_{i=1}^t V_{N/q_i}
       \ \Bigm|\ V_N^k\!\!\prod_{\{i,j\}\in E(G)}V_{N/(q_i q_j)} .
\end{equation}
On this prescribed family the divisibility test is coNP-complete. For products using just $V_N$ and $V_{N/q_i}$, divisibility is decidable in polynomial time, even with arbitrary binary nonnegative exponents on both sides.
\end{theorem}
\begin{proof}
For a prime dividing $V_N$, put $x_i={\bf1}_{r_p\mid N/q_i}$ and $S=\{i:x_i=1\}$. The order on the right minus that on the left, divided by $e_p$, is
\[
             k-|S|+|E(G[S])|.
\]
Every subset occurs by the primitive-divisor argument. Deleting one endpoint per remaining induced edge leaves an independent set of size at least $|S|-|E(G[S])|$. Taking $S$ independent proves equality of the maximum of this difference with $\alpha(G)$. Hence nondivisibility is equivalent to the existence of an independent set of size $k+1$, giving completeness by the classical independent set problem. With just one deletion the difference is affine in $x$. Its minimum is the constant plus the sum of the negative coefficients, computable directly.
\end{proof}

More generally, after dividing by $e_p$, the exponents of $V_{N/\prod_{i\in J}q_i}$ give exactly the Boolean monomials $\prod_{i\in J}x_i$. One can evaluate an integer polynomial on the entire cube by placing its positive and negative coefficient terms on opposite sides. For example the number of violated clauses of a 3-CNF minus one gives a divisibility test for unsatisfiability. This is the order calculation behind the clause construction of Plaisted \cite{Pl}. Here the same fixed index set works for every graph or verifier of the indicated size, including for Fibonacci numbers.

\section{A linear bound for arbitrary binary recurrences}\label{sec:binary}

The initial values need not be $0,1$, and the recurrence parameters need not be coprime. Let
\[
 u_{n+2}=P u_{n+1}-Q u_n,\quad
 \Delta=P^2-4Q,\quad F=u_1^2-Pu_0u_1+Qu_0^2 .
\]
Assume $Q\Delta F\ne0$ and that the ratio $\gamma=\alpha/\beta$ of the characteristic roots is not a root of unity. The condition $F\ne0$ says that both characteristic components occur. For a positive integer $W$, let
\[
 R=|6WQ\Delta F|,\qquad
 L=\operatorname{bits}(2+|P|+|Q|+|u_0|+|u_1|+W).
\]

\begin{theorem}\label{thm:linear}
At every $n\ge6400L$,
\[
 \boxed{\displaystyle
 \prod_{\substack{p\nmid R\\p\parallel u_n}}p
       \ge \exp(.01n h(\gamma))\ge2^{n/200}.}
\]
In particular, every powerful term, and every nonzero term that is a rational $W$-unit times a proper rational power, occurs before this linear cutoff. All proper-power orders of all such terms can be listed in deterministic polynomial bit time. The linear order of the bound in $L$ is optimal.
\end{theorem}

The classical effective finiteness theorems of Peth\H{o} and Shorey--Stewart are described in \cite[Section 2]{BMS}; their general estimates are large. The simple-prime estimate detects powerful terms as well as perfect powers and allows arbitrary finite support.

\begin{lemma}\label{lem:shift}
Suppose $\gamma\in\Q$ with $|\gamma|>1$, or $\gamma$ is quadratic, nontorsion and of norm one. Let $\theta\ne0$ belong to the same field, and let $S$ contain $2,3$, its ramified primes and the supports of $\gamma,\theta$. Write $h=h(\gamma)$, $t=h(\theta)$ and $C=\cost_K(S)$. If $nh>5t+3$, then
\[
 \mass_S(\gamma^n/\theta)\ge .036nh-2t-6C-1.
 \tag{20}\label{eq:shift}
\]
In these fields $h\ge(\log2)/2>.34$.
\end{lemma}

\begin{proof}
If $Z(\gamma)\ge .8h$, then $Z(\gamma^n/\theta)\ge .8nh-t$ and its height is at most $nh+t$. Equation~\eqref{eq:A} gives
\[
 \mass_S(\gamma^n/\theta)>
 .0378nh-.798t-4C.
\]
If the argument is rational in $(0,1)$, invert it. The simple mass outside $S$ is unchanged, and the finite zero mass of the inverse is its full height, giving a stronger bound.

In the other case $\gamma$ is real quadratic of norm one. At either embedding,
$|\log|\gamma||=2(h-Z(\gamma))>.4h$. Since $|\log|\theta||\le2t$, the two conjugate moduli of $x=\gamma^n/\theta$ are each at least two or at most one half. Thus
$Z(1-x)\ge h(x)-\log2\ge nh-t-\log2$. Equation~\eqref{eq:B} gives
\[
 \mass_S(x)\ge
 \left(1-\frac1{6\cdot .173}\right)nh
 -\left(1+\frac1{6\cdot .173}\right)t-\frac C{.173}-\log2,
\]
which implies \eqref{eq:shift}. Nonreal quadratic norm-one elements have all archimedean moduli one, hence $Z(\gamma)=h$, and rational elements with $|\gamma|>1$ also lie in the first case.

For the height lower bound, a quadratic minimal polynomial has the form $aT^2-bT+a$. If $a\ge2$ its leading coefficient suffices. If $a=1$, nontorsion gives $|b|\ge3$ and Mahler measure at least $(3+\sqrt5)/2$. The rational lower bound is $\log2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:linear}]
Write
\[
 c=\frac{u_1-u_0\beta}{\alpha-\beta},\quad
 d=\frac{u_0\alpha-u_1}{\alpha-\beta},\quad
 \theta=-d/c,\qquad u_n=c\beta^n(\gamma^n-\theta).
\]
Rational roots are integers and can be ordered with $|\gamma|>1$. Otherwise $\gamma$ is quadratic of norm one. Outside $R$, the roots, $c,d,\theta$ are units, by
$(u_1-u_0\alpha)(u_1-u_0\beta)=F$. These primes are unramified. Consequently the simple mass in \eqref{eq:shift} is the logarithm of the product in the theorem; rationality of $u_n$ makes the local weights above each rational prime sum to one.

Since $L\ge3$ and the root moduli are at most $1+2^L$, the numerator and denominator defining $\theta$ are algebraic integers of conjugate moduli at most $2^L(2+2^L)$. Thus $t\le 2L\log2+1$ by the projective height bound. Since $R\le90\cdot 2^{7L}$ and the field is at most quadratic,
\[
 C\le1+\log(48R)\le1+\log4320+7L\log2.
\]
Consequently $2t+6C+1<56L<.026(6400L)(.34)$, and $nh>5t+3$. Equation~\eqref{eq:shift} proves the mass bound.

Evaluate the initial segment $n<6400L$. Each term has $O(L^2)$ bits. Repeated gcd removes the $W$-support. For residual absolute value greater than one test each exponent up to its bit length by integer roots. The sign can be absorbed in the unit. Residual units admit every exponent and zeros are recorded separately. This proves polynomial bit complexity and output size. For optimal order, the fixed recurrence with $P=3,Q=2$ and
$u_n=2^n-(2^m-9)$ has input length $\Theta(m)$ and $u_m=9$.
\end{proof}

\begin{corollary}\label{cor:family}
Take $s$ recurrences with common $P,Q$, both components nonzero and pairwise nonproportional initial pairs. Let $L$ be the bit length of
$2+|P|+|Q|+W+\sum_j(|u^{(j)}_0|+|u^{(j)}_1|)$.
For every $n\ge(6400+1100(s-1))L$, their full integral valuation lattice outside $W$ is $\Z^s$. Each term has simple primes dividing none of the other terms, with product at least $\exp(.01nh(\gamma))$.
\end{corollary}
\begin{proof}
Fix $i$. Enlarge the support for this sequence alone by the
prime factors of $\prod_{j\ne i}|D_{ij}|$, where
$D_{ij}=u^{(i)}_1u^{(j)}_0-u^{(i)}_0u^{(j)}_1$.
If a prime outside that support divides both terms at time $n$,
it divides the determinant of their two consecutive state vectors.
That determinant is $Q^n D_{ij}$ up to sign, which is impossible.
Each $|D_{ij}|<2^{2L}$, so the increase in $6C$ in
\eqref{eq:shift} is at most $12(s-1)L\log 2$ because all newly
added primes are unramified and exceed three. Since
$12\log 2<.026\cdot1100\cdot .34$, the preceding mass estimate
holds for this coordinate alone. Repeating for each $i$ gives
every standard basis row.

Proportional pairs can instead be grouped, with their rational scalar multipliers retained in the gcd-free lattice. Auxiliary compact products are handled by adding their raw bases to the witness-exclusion cost and retaining their rows in the output.
\end{proof}

\note{Polynomial coefficients and exceptional indices}
Let $a_j,b_j\in\Z[T]$ have degree at most $d$, and consider
$v^{(j)}_n=b_j(n)U_n-Qa_j(n)U_{n-1}$. Suppose
$F_j=b_j^2-Pa_jb_j+Qa_j^2$ and the pairwise determinants $b_ia_j-a_ib_j$ are not identically zero. Let $B$ be the bit length of two plus $|P|+|Q|+W$ and the sum of absolute coefficients. Put
\[
 C=6400+1100(s-1),\quad
 k=\lceil\log_2(8C(B+d))\rceil,\quad
 N=2C(B+dk);
\]
for one sequence take $C=6400$. At every $n\ge N$ outside the finite integer-root list of those polynomials, Corollary~\ref{cor:family} applies, because the specialized input length is at most $B+d\operatorname{bits}(n+1)$ and
$n\ge C[B+d\operatorname{bits}(n+1)]$.
The latter follows from $\log_2(N+1)+1\le2k$ and monotonicity of $n/(B+d(\log_2(n+1)+1))$ in this range.
The exceptional indices have polynomially bounded bit length. Specialize first there, then cancel, regroup or identify monomials. This avoids expanding an exponential term at a large collision. An identically monomial branch retains its scalar-polynomial power problem.

\note{Shifted orbits in variable degree}
Lemma~\ref{lem:shift} has an effective version for $\gamma,\theta\in K^\times$ with $D=[K:\Q]$ and $\gamma$ nontorsion. Let $T\ge h(\theta)$, let $R$ support their finite orders and all ramification, and put
\[
 C=5+(1+\operatorname{bits}(D))\operatorname{bits}(R),\qquad
 K_*=10^{24}D^6(T+C+1).
\]
If $n>K_*(\operatorname{bits}(n)+3)$, the simple-prime-ideal mass of $\gamma^n-\theta$ outside $R$ is at least $.02nh(\gamma)$. In the low finite-mass case, apply \cite{BW} to
$n\log\gamma-\log\theta-2k\log(-1)$, with $|2k|\le n+2$. At every embedding the loss in $Z(1-\gamma^n/\theta)$ is bounded by
\[
 E=10^{14}D^4\log(6D)(h(\gamma)+4/D)(T+4/D)\log(2n+4)+2.
\]
The lower height bound from \cite{V} gives
$E/h(\gamma)\le10^{21}D^6(T+1)(1+\log(2n+4))$.
Equation~\eqref{eq:B} and the displayed cutoff then give the claim. The high finite-mass case uses \eqref{eq:A}. This also permits dense polynomial shifts whose coefficient heights and support costs grow polynomially in $\operatorname{bits}(n)$. For clarity, the three modified heights in the logarithm estimate
are at most $h(\gamma)+4/D,T+4/D,4/D$, and the three-logarithm
constant is below $2\cdot10^{12}D^5\log(6D)$. At embeddings with
$|1-x|\ge1/2$ a loss $\log 3$ suffices, since $|x|\le1+|1-x|$.
At the other embeddings $|\log x|\le2|1-x|$ and the linear form
is nonzero by $nh(\gamma)>T$. The finite poles of $x$ and $1-x$
agree. Thus $Z(1-x)\ge nh(\gamma)-T-E$. Using
$h(\gamma)\ge1/(10^5D^2)$ in the bound for $E$ gives the claimed
ratio, and the loss after division in~\eqref{eq:B} is at most
$10^{22}D^6(T+C+1)(\operatorname{bits}(n)+3)$ in units of
$h(\gamma)$. 
For dense $F_i(n,T)\in K(n)[T]$, specialize at the given $n$,
cancel common factors and write $F_i=c_i\prod_j f_j^{e_{ji}}$
with distinct monic irreducibles. Include the coefficients'
denominators, the orders of the $c_i$, discriminants and pairwise
resultants in the excluded support. At a root $\theta_j$ of $f_j$,
a simple prime of $\gamma^n-\theta_j$ outside this support gives
\[
 \bigl(v_{\mathfrak p}(F_i(n,\gamma^n))\bigr)_i=(e_{ji})_i.
\]
Indeed the other roots remain distinct on reduction, and the
place is unramified, so the order descends unchanged. Conversely
every remaining row is an integral combination of these rows and
the scalar rows of Section~\ref{sec:ideal}. The field degrees,
root heights and support costs are polynomially bounded in the
dense input and $\operatorname{bits}(n)$. Failure of the cutoff
therefore bounds $n$ by a polynomial in the input size, where
direct expansion applies.

\section{Long products and finite modules of weights}\label{sec:long}

Write a compact rational centre as $X=\prod b_\nu^{e_\nu}$, with explicit rational bases and signed binary exponents. Let $R$ be a positive integer supporting those bases, all auxiliary compact products $C_j$, and the requested excluded primes $T$. For an integer $H\ge1$, define
\[
 \kappa=.130h(X)-.798\log H-4\log R-16H-24.
\]

\begin{theorem}\label{thm:window}
By $\HH$, if $h(X)\ge128H+32\log R+256$, every nonzero shift $i$ with $|i|\le H$ has simple primes $p>2H$, outside $R$, whose product is at least $e^\kappa>1$. Each of these primes divides no other shift $X+j$ in that interval. Hence for arbitrary integer weights $w_{ij}$,
\[
 Y_j=C_j\prod_{i\in I}(X+i)^{w_{ij}}
 \quad\Longrightarrow\quad
 \boxed{\mathcal R_T(Y)=\mathcal R_T(C)+
             \sum_{i\in I}\Z(w_{ij})_j.}\tag{21}\label{eq:weights}
\]
The same formula holds with each factor replaced by $(X+i)/i$, for $0\notin I$.
\end{theorem}

\begin{proof}
Exclude primes dividing $6R$ and primes at most $2H$. The cost is at most
$6+\log R+\vartheta(2H)\le6+\log R+4H$, using the elementary bound $\vartheta(v)\le2v$. Apply \eqref{eq:A} to $x=-X/i$ when $|X|\ge1$ and to $x=-i/X$ otherwise, inverting if the result lies in $(0,1)$. Its finite zero mass is at least $h(X)-\log|i|$ and its height at most $h(X)+\log|i|$. Thus the simple mass is at least $\kappa$. The stated cutoff makes it positive and also excludes $X=-i$. A prime above $2H$ dividing two shifts would divide their nonzero difference of absolute value at most $2H$.

At each selected prime the valuation row is exactly $(w_{ij})_j$. Every other row of $Y$ equals its scalar row plus an integral combination of these rows. Subtraction gives both inclusions in \eqref{eq:weights}. For normalized shifts, all orders of the denominators $i$ also contribute integral combinations of the same weight rows; the private primes exceed $H$.
\end{proof}

The support parameter matters. An arbitrary integer $X$ given as one raw base may have $\log R\ge h(X)$ and fail the cutoff. A compact power such as $X=2^E$ with binary $E$ can meet it on an exponentially long interval. One may choose
$E=512H+128\operatorname{bits}(R_{\rm raw})+1024$ before adding the base two to $R$. Gcd cancellation and integer logarithmic bounds certify the cutoff without expanding $X$.

Equation~\eqref{eq:weights} also retains quantitative information beyond a lattice. For each nonzero vector $v$, the logarithmic mass of good primes whose row is exactly $v$ is at least
$\kappa\,\#\{i:w_i=v\}$, because distinct shifts have disjoint sets of simple primes. For unweighted products the simple-prime mass is at least $|I|\kappa$. This is stronger multiplicity information than the distinct-prime assignments appearing in Grimm's problem; the latter has longer unconditional windows \cite{EP}.

\begin{theorem}\label{thm:weights}
In Theorem~\ref{thm:window}, suppose the weights are supplied by polynomially many binary intervals, with integer-valued polynomial coefficients of degree at most $d$ on each interval, in the dense binomial basis. Then the full integral lattice and every simultaneous affine power count are computable in deterministic polynomial bit time. There is no cost proportional to the number of interval points.

The same conclusion holds for Lucas or Lehmer products
$Y_j=\prod_n|U_n|^{w_{nj}}$ if the last $\min(d+1,b-a+1)$ indices of every polynomial piece $[a,b]$ are at least $2^{173}$. A simple primitive prime witness can replace this condition at any index.
\end{theorem}

\begin{proof}
Newton's formula
\[
 w(a+r)=\sum_{k=0}^d\binom rk\Delta^kw(a),\qquad
 \Delta^kw(a)=\sum_{j=0}^k(-1)^{k-j}\binom kjw(a+j)
\]
shows that $d+1$ consecutive values generate all weight rows integrally. Reversal gives the same assertion for the final consecutive values. Split overlapping intervals at their endpoints, and generate at most $d+1$ rows per piece. Binary endpoints give polynomial bit lengths to these values. Join the scalar rows in \eqref{eq:weights} and take Hermite form.

For Lucas products, every prime row is an integer combination of weight rows. Process the final interpolation indices in descending order. A simple primitive prime at rank $n$ gives
\[
 (v_p(Y_j))_j=w_n+\sum_{m>n}v_p(U_m)w_m.
\]
Rows from later pieces, and later points of the current final window, have already been recovered. Subtract them, then use backward Newton interpolation to recover the whole piece. This proves equality of lattices. A primitive prime is unnecessary whenever the next weight row already lies in the recovered lattice. Finally use \eqref{eq:smith}.
\end{proof}

\begin{center}
\begin{tikzpicture}[>=stealth,font=\small\sffamily,
 box/.style={draw=ink,rounded corners,align=center,text width=41mm,minimum height=13mm},
 wide/.style={draw=sea,rounded corners,align=center,text width=67mm,minimum height=13mm}]
\node[box] (shift) at (-2.6,0) {Shifted factors\\private simple primes};
\node[box] (lucas) at (2.6,0) {Lucas terms\\descending primitive rows};
\node[wide] (weights) at (0,-2) {Module generated by the weight rows\\polynomials, recurrences or automata};
\node[box] (powers) at (-2.6,-4) {Hermite form\\all affine power counts};
\node[box] (support) at (2.6,-4) {Individual directions and weights\\needed for gcd magnitudes};
\draw[->,thick] (shift)--(weights);
\draw[->,thick] (lucas)--(weights);
\draw[->,thick] (weights)--(powers);
\draw[->,dashed] (weights)--node[right,text width=25mm,align=center,font=\scriptsize]{additional\\information}(support);
\end{tikzpicture}
\end{center}
The two prime mechanisms give the same finite module. The dashed edge records the observation that the module alone does not determine.

\note{Recurrence and automaton weights}
For $w(n)=rA^nC$ with an explicit integer $d\times d$ matrix, Cayley--Hamilton reduces an interval to its first $d$ rows. At any binary composite modulus $q$, binary matrix powers compute these rows modulo $q$ in polynomial time. If $\det A$ is a unit modulo $q$, the final $d$ rows also suffice, so the Lucas prefix argument applies.

More generally let $w(n)=rA_{b_1}\cdots A_{b_k}C$ on the $k$ binary digits of $n$, including leading zeros. Digit dynamic programming for a binary interval has four states, according to equality with the lower and upper prefixes. Store the module of reachable rows in each state. A transition takes its matrix image, while a merge takes the sum. Hermite form after adjoining $qI$ compresses to at most $d$ generators and retains all nonunit elementary divisors. Induction proves correctness. The cost is polynomial in $k$, the displayed dimensions and $\log q$. Position-dependent matrices and an explicit regular-language restriction are included. Exact integer recurrence values can have exponential bit length, which is why we compute the module at the requested modulus. For a Lucas interval starting below the uniform bound, compute both its full weight module and its module above $2^{173}$. Equality suffices: descending primitive rows put the high module inside the actual valuation module, which in turn lies inside the full weight module. Two aggregator calls therefore handle every initial segment satisfying this test, including singular state recurrences and weighted automata.

\note{Factorial ratios}
Put $n!_U=\prod_{i=1}^n|U_i|$. If $n=n_1+\cdots+n_k$ with $k\ge2$ and all $n_j>0$, then
\[
 \frac{n!_U}{n_1!_U\cdots n_k!_U}
\]
has order one at every simple primitive prime of $U_n$. For $n\ge2^{173}$, its simple-prime product is at least $A^{\varphi(n)/100}$ and it is not a proper rational power. This includes the integral Lucas and Fibonacci multinomial cases. For coprime positive integer roots Theorem~\ref{thm:lucas} gives the threshold $2^{36}$. In particular this applies to Gaussian binomial coefficients at integer bases. The conclusion does not require a separate integrality assertion for the quotient.

For example, on $1\le n\le H=10^{100}$ take weights
$2$, $3(n-1)$, $6\binom{n-1}{2}$ and their sum. Three rows generate the full lattice of the four Lucas products. If $6\mid q$, exactly $36q$ vectors in $(\Z/q)^4$ give a $q$-th power. The computation uses three weight evaluations and no expanded Lucas term.

\section{One point preserving divisibility and finite field diagrams}\label{sec:affine}

The point in Theorem~\ref{thm:univ} preserves an integral lattice. A common affine line gives the stronger private-prime property needed for divisibility.

\begin{theorem}\label{thm:affine}
For every binary description bound $s\ge2$, a deterministic polynomial-time construction gives one positive integer tuple $z$, represented by polynomial-length division-free circuits, such that every primitive nonconstant irreducible factor $F_i$ occurring in any nonzero gate numerator or denominator of any rational circuit of description length at most $s$ has a prime $p_i$ with
\[
 v_{p_i}(F_j(z))=\delta_{ij}.
 \tag{22}\label{eq:private}
\]
The primes avoid all source constant contents. All zero statuses, valid divisions, integral order lattices and genuine rational power classes are preserved. For primitive polynomial outputs the generated valuation cones are also preserved, so divisibility is preserved and reflected. For arbitrary positive exponents $e_i$, the least positive prime order of $\prod_iF_i(z)^{e_i}$ is $\min_{e_i>0}e_i$.
\end{theorem}

\begin{proof}
Use the circuit bounds of Theorem~\ref{thm:univ}. Put
\[
 D=2^{6(s+1)},\quad H=(D+1)^{s+2},\quad
 U=100(D+1)^4(H+1),\quad B=U+1.
\]
The product of all cleared nonzero source gates has degree and binary logarithmic coefficient norm at most $D$. Let $C_0$ be its content and $F$ the product of its distinct primitive nonconstant factors. Then
$d=\deg F\le D$, $\log_2|C_0|\le D$, and $\log_2\|F\|_1\le H$.
For the last bound apply the degree-preserving Kronecker substitution to the full product and use the ordinary coefficient bound for a univariate integral divisor.

For formal independent tuples $a,b$, the polynomial
\[
 Q(a,b)=F(a)F_d(b)\operatorname{disc}_X F(a+bX)
\]
is nonzero, where $F_d$ is the top homogeneous part. Indeed the substitution $a\mapsto a+bX$ is a polynomial-ring automorphism, and its distinct nonconstant factors stay irreducible over $\Q(a,b)[X]$ by Gauss's lemma. Their $X$-degrees are positive, so characteristic zero gives a nonzero discriminant. The determinant formula yields
\[
 \deg Q\le4D^2,\qquad
 \log_2\|Q\|_1\le20D(H+D+\log_2(D+1))<U .
\]
Choose
\[
 a_i=2^{2UB^{2i-2}},\quad b_i=2^{2UB^{2i-1}},\quad
 n=B^{4s+20},\qquad z_i=a_i+b_i2^n.
\]
All exponents have polynomial bit length. Base-$B$ separation makes the monomials of $Q(a,b)$ distinct powers of $2^{2U}$; its leading nonzero term dominates all others. Thus the line product $F_{\rm line}(X)=F(a+bX)$ is squarefree, has degree $d$ and nonzero constant term.

Writing $H_L=\log_2\|F_{\rm line}\|_1$, the same determinant estimates give
\[
 H_L\le4U^2B^{2s-1},\quad
 \operatorname{bits}\bigl|6C_0\operatorname{lc}(F_{\rm line})
 F_{\rm line}(0)\operatorname{disc}(F_{\rm line})\bigr|
 \le100U^3B^{2s}.
\]
The cutoff of Theorem~\ref{thm:dense} is less than $40000U^4B^{2s}$, whereas $h_2(2^n)=n$ exceeds it. Apply its simple-prime argument to a root of each source line factor. Outside the discriminant support, distinct roots have distinct reductions. The resulting rational prime is simple on that factor and absent from every other one, proving \eqref{eq:private}.

For outputs $f_j=c_j\prod_iF_i^{a_{ij}}$, the primes dividing a single factor give every horizontal row $a_{i,*}$ and avoid the $c_j$. Every other row is its constant row plus an integral combination of horizontal rows, so both integral lattices coincide. If all contents have absolute value one, these combinations have nonnegative coefficients. The generated cones coincide as well. The fullness statement follows because all factor orders are nonnegative and each individual exponent occurs at its private prime.

For a $q$-th power test, the private primes force all horizontal exponents to be divisible by $q$. Removing those powers leaves exactly the same signed constant before and after evaluation. This also proves genuine even-power preservation.
\end{proof}

Scalar contents impose a necessary qualification on divisibility. At every integer $z$, either $2\mid z$ or $2\mid z+1$, although neither $T/2$ nor $(T+1)/2$ is an integer polynomial. Contents must therefore be retained separately or their support inverted. The theorem preserves the cone, not the individual normalized valuation directions: accidental common primes may still occur.

\begin{lemma}\label{lem:fieldprivate}
Let $K$ be a number field and $B\in\Z[T_1,\ldots,T_s]$ primitive and squarefree. Exclude the ramified rational primes and the leading coefficients of its rational factors. If a rational point gives a private simple rational prime for each rational irreducible factor of $B$, then every normalized irreducible $K$-factor of $B$ has a private simple prime ideal.
\end{lemma}
\begin{proof}
First let $K/\Q$ be Galois. For a rational factor divided by its leading coefficient, the Gauss valuation is zero outside that coefficient's support. Each normalized field factor has Gauss valuation at most zero because one coefficient is one. Additivity forces them all to have Gauss valuation zero, so all their coefficients are integral there. Above a simple rational prime, the normalized factor orders are nonnegative integers summing to one. Exactly one factor has order one. Galois transitivity on the $K$-factors transports this prime ideal to each factor. For general $K$, apply the argument in its normal closure and restrict. A rational prime unramified in $K$ is unramified in its normal closure, a compositum of conjugate unramified local extensions, so restriction preserves order one.
\end{proof}

For finitely many polynomials over $K$, use the squarefree primitive product of their norms as $B$. After excluding constant supports, Lemma~\ref{lem:fieldprivate} proves, simultaneously for every integer vector $e$ and every $q\ge1$,
\[
 \prod_j f_j(z)^{e_j}\in K^{\times q}
 \quad\Longleftrightarrow\quad
 \prod_j f_j^{e_j}\in K(T)^{\times q}.
 \tag{23}\label{eq:fieldclasses}
\]
It also preserves the full integral ideal-order lattice and, away from that support, the divisibility cone. The bound charges the original field degree and coefficient data, rather than the degree of a normal closure.

\begin{theorem}\label{thm:nilpotent}
Let a finite Galois extension of $\Q(T)$ with nilpotent group $G$ have a finite \'{e}tale model over
$\Z[1/R,T,1/B]$, where $B$ is primitive and squarefree. One can construct a positive integer specialization, succinct in the degree and height bounds of this finite model, that retains the full group $G$. The degrees, inclusions and intersections of all intermediate fields are retained simultaneously.
\end{theorem}

\begin{proof}
Enlarge the excluded support by the primes dividing $|G|$ and the relevant leading coefficients, and use Theorem~\ref{thm:affine} for $B$. Suppose the specialized decomposition subgroup $H$ were proper. A maximal subgroup $M$ containing it is normal of prime index $\ell$, since $G$ is finite nilpotent. The fixed field of $M$ is cyclic of degree $\ell$.

Pass to $K=\Q(\zeta_\ell)$. Its degree divides $\ell-1$, so this cyclic degree remains $\ell$. Kummer theory represents it by
$u=c\prod_g g^{e_g}$, modulo an $\ell$-th power, where $0\le e_g<\ell$ and the $g$ are normalized $K$-factors of $B$. Horizontal unramifiedness gives this support. Vertical unramifiedness outside $R\ell$ gives $\operatorname{ord}_{\mathfrak p}c\equiv0\pmod\ell$ there. A nonzero $e_g$ is detected by its private ideal from Lemma~\ref{lem:fieldprivate}. If all $e_g=0$, the nontrivial constant extension stays unchanged. Thus this quotient retains degree $\ell$ at the specialization, contradicting $H\subseteq M$. Therefore $H=G$.

Full-group preservation retains the entire intermediate-field diagram. Composita of finitely many nilpotent Galois extensions are handled by the union of their branch data, since their group embeds in a finite product of nilpotent groups.
\end{proof}

For a general finite model with degree bound \(D\), binary logarithmic coefficient-norm bound \(H\), and excluded-integer bit bound \(E\), the construction above uses \(U=100(D+1)^4(H+E+1)\) and the same formulas for \(B,a_i,b_i,n\). This includes the additional support without enumerating the covers.

The same proof works over a fixed number field after adjoining the requisite roots of unity. In particular, towers of roots of orders $p^a$ for one fixed prime $p$ have $p$-group normal closure over a cyclotomic constant field. Their entire algebraic field diagram is preserved. For a bounded circuit description, the finite-model degree and logarithmic height bounds are $2^{\mathrm{poly}(s)}$, as follows from the monic presentation used in the proof of
Lemma~\ref{lem:character} below. In detail, clearing each radical
denominator gives $W_i^{d_i}=A_i B_i^{d_i-1}$. The products of the
$d_i$ bound the ranks of the resulting free algebras. Norms of
nonzero radicands and denominators on the chosen branch, together
with the root indices, exclude the branch and ramification loci.
The determinant bounds there apply also to these norms. The resulting point has polynomial circuit length. Real even-root branches additionally require their radicands to remain positive; the theorem here concerns the algebraic fields. For arbitrary finite groups the argument preserves their nilpotent quotients. Its maximal-subgroup step is the precise restriction on the group.

\begin{corollary}\label{cor:allnilpotent}
For a fixed arithmetic open
$X=\operatorname{Spec}\Z[1/R,T_1,\ldots,T_s,1/B]$,
the same point can be chosen to preserve \emph{every} connected finite nilpotent Galois cover of $X$ at once, with no bound on its degree or on its group primes. Equivalently its $\Q$-valued point induces a surjection from the maximal pro-nilpotent quotient of the absolute Galois group of $\Q$ onto the maximal pro-nilpotent quotient of $\pi_1(X)$.
\end{corollary}
\begin{proof}
Write $D=\deg B$. A nonconstant cyclic extension of prime degree $\ell$, unramified on $X$, has $\ell-1\le D$. To prove this, pass to $K=\Q(\zeta_\ell)$ and represent its Kummer class by $u=c\prod_g g^{e_g}$. If the class is nonconstant, some $e_g\ne0$. The cyclic extension and $K$ are linearly disjoint, so their Galois groups commute. Consequently, for $\tau\in\operatorname{Gal}(K/\Q)$, the Kummer class transforms by the faithful cyclotomic character:
$[\tau u]=[u]^{\chi(\tau)}$. A $\tau$ fixing a factor with nonzero exponent must therefore have $\chi(\tau)=1$, hence must be the identity. Its orbit has $\ell-1$ distinct positive-degree factors of $B$, proving the bound. When $D=0$ every such quotient is constant.

Thus it suffices to exclude the finitely many primes at most $D+1$ in the private-prime construction. Larger-prime cyclic quotients are constant and retain their degree automatically. The proof of Theorem~\ref{thm:nilpotent} now works for every cover of this model, with the same point. Surjectivity on all finite nilpotent quotients gives the stated profinite surjectivity, since the image of a compact group is closed.
\end{proof}

This uses a morphism $\operatorname{Spec}\Q\to X$. It extends over $\Z[1/(RB(z))]$, so the same surjection factors through $G_{\Q,S_z}^{\mathrm{nil}}$, with $S_z$ the prime support of $RB(z)$. The finite ramification set is independent of the cover. It does not require an integral point over the original $\Z[1/R]$; the value $B(z)$ has new prime divisors. If a supplied polynomial presentation is also to remain separable and irreducible, include its discriminant, leading coefficient and denominator locus in $B$, and their constant contents in $R$. An arbitrary primitive generator can otherwise collide after specialization even when the underlying field cover retains its degree.

\begin{theorem}\label{thm:geonil}
By $\HH$, the same compact point preserves every connected finite \'{e}tale Galois cover of $X$ whose geometric Galois subgroup is nilpotent. The absolute group and its constant-field degree are unrestricted. All normalized intermediate-field degrees, inclusions and intersections are preserved.
\end{theorem}
\begin{proof}
Let $L/\Q(T)$ be the generic Galois extension, let $C$ be its full constant field, and put $N=\operatorname{Gal}(L/C(T))\triangleleft G$. The constant quotient has normalization
$\mathcal O_C[1/R,T,1/B]$, which is finite \'{e}tale over $X$. For $p\nmid R$, primitivity of $B$ leaves the vertical Gauss prime $(p)$. Its ramification indices in the constant extension are precisely those of $C/\Q$ above $p$. \'Etaleness therefore makes $C$ unramified outside $R$.

Consider a cyclic prime quotient $E/C(T)$ of the nilpotent $N$-cover. If $\ell\mid R$ or $\ell\le\deg B+1$, each chosen rational private prime is unramified in $K=C(\zeta_\ell)$. Lemma~\ref{lem:fieldprivate} applies independently of $[K:\Q]$. Horizontal unramifiedness and vertical unramifiedness after inverting $\ell$ give the same Kummer form as before. A nonzero factor exponent is detected by its private ideal; a constant class stays unchanged.

If $\ell\nmid R$ and $\ell>\deg B+1$, then $C\cap\Q(\zeta_\ell)=\Q$, since every nontrivial subfield of the prime-conductor cyclotomic field ramifies at $\ell$. Thus $\operatorname{Gal}(C(\zeta_\ell)/C)$ has its full faithful character of order $\ell-1$. The orbit argument in Corollary~\ref{cor:allnilpotent} forces all horizontal exponents to vanish. The quotient is constant, and survives. In fact the maximality of $C$ excludes a nontrivial constant quotient inside $L$.

Let $H\le G$ be the specialization group. The relative group is $H\cap N$. Every cyclic prime quotient of $N$ survives, so its nilpotence gives $H\cap N=N$. The unchanged Galois constant field gives $H\twoheadrightarrow G/N$. Hence $H=G$. If $\deg B=0$, every cyclic relative quotient is constant and $N=1$, so the same conclusion holds at every point.
\end{proof}

This includes absolute groups that are nonsolvable, for example a geometric quadratic extension over a constant field with group $S_5$. For a cyclic degree-$\ell$ cover over $\Q(T)$, the orbit proof also shows that $\ell-1$ divides the degree of every ramified rational irreducible factor of $B$.

Here is an equivalent inverse-limit form. Put $\Pi=\pi_1(X)$ and let $N_0$ be the image of the geometric generic fundamental group. It is closed and normal: connected finite \'{e}tale covers of normal integral $X$ have connected generic fiber, so the rational generic-fiber group maps onto $\Pi$. Define, for this paragraph, $K_0=\ker(N_0\to N_0^{\mathrm{nil}})$. This is characteristic in $N_0$, hence normal in $\Pi$. The point induces
\[
 G_{\Q,S_z}\twoheadrightarrow\Pi/K_0.
\]
Indeed every finite quotient of $\Pi/K_0$ has nilpotent geometric image and is preserved by Theorem~\ref{thm:geonil}. Conversely every such quotient kills $K_0$. Compactness turns surjectivity on all finite quotients into the displayed surjection. The arithmetic constant quotient is retained, so the source here is the full Galois group.

\note{Classical qualitative existence}
Qualitative simultaneous preservation also follows without using $\HH$.
Let $D=N_0^{\mathrm{nil}}$. Only the finitely many primes dividing $R$ or at most $\deg B+1$ occur, by the unconditional orbit argument. Each pro-$p$ factor is finitely generated, as an image of the geometric fundamental group of a complex affine complement. Thus $V=D/\Phi(D)$ is finite. The quotient $E=(\Pi/K_0)/\Phi(D)$ is an extension of $G_{\Q,R}$ by $V$. Every proper closed subgroup $J<E$ surjecting onto $G_{\Q,R}$ has index at most $|V|$. Harada--Hiranouchi \cite[Theorem 2.9]{HH} prove smallness of the arithmetic fundamental group, so there are only finitely many such $J$. One finite quotient detects all of them. Integral Hilbert irreducibility gives a point surjecting onto this quotient, hence onto $E$, and the Frattini property gives surjectivity onto $\Pi/K_0$.

The construction above gives an explicit deterministic point with polynomial circuit size and private unit valuation rows. These yield the simultaneous lattice, divisibility and power-class conclusions in addition to an effective realization of the qualitative cover statement.

For regular solvable covers with nonnilpotent geometric group, induction reaches cyclic extensions over intermediate function fields. Their Kummer classes include divisor-class obstructions not measured by private polynomial primes over $K(T)$. The current theorem specifies the groups for which the full specialization argument closes.

\section{Ideal circuits and powers of field elements}\label{sec:element}

The ideal computations can retain their entire normalized valuation support. Let $\mathcal O$ be an explicit order in a number field, and initially exclude its discriminant support. Gcd refinement of explicit ideals \cite{Ge} gives pairwise coprime proper ideals $B_j$ and exponent rows $E_j$. At a prime ideal dividing $B_j$, the joint valuation row is a positive multiple of $E_j$. Thus the normalized rows give exactly the complete set of valuation directions, and $Ea\ge0$ decides integrality of a product with exponent vector $a$. No saturation or linear-span operation is needed for this cone.

\begin{proposition}\label{prop:idealroot}
For an integral ideal $I$ supported away from the order discriminant, $I$ is a $q$-th ideal power if and only if every additive Smith invariant of $\mathcal O/I$ is an integer $q$-th power. Its root can then be constructed in deterministic polynomial bit time without prime factorization.
\end{proposition}
\begin{proof}
At an unramified rational prime, the additive Smith exponents are precisely the ideal orders $v_{\mathfrak p}(I)$, each repeated by its residue degree. This proves the criterion. Write the Smith entries as $c_i^q$, then gcd-refine $I,c_1\mathcal O,\ldots,c_D\mathcal O$. At a prime $\mathfrak p$ with $v_{\mathfrak p}(I)=qk_{\mathfrak p}$, the local gcd of the initial orders is
\[
 g_{\mathfrak p}=\gcd(qk_{\mathfrak p},
                        \{k_{\mathfrak q}:\mathfrak q\mid p\}).
\]
The local subtraction steps preserve this gcd. At termination only one coprime factor meets $\mathfrak p$, with order $g_{\mathfrak p}$. Since $g_{\mathfrak p}\mid k_{\mathfrak p}$, its recorded exponent in $I$ is divisible by $q$. Divide these exponents by $q$ and multiply the factors. Norm bounds control every intermediate lattice. Binary $q$ causes no problem: a nonunit integer whose bit length is smaller than $q$ cannot be a $q$-th power.
\end{proof}

Root extraction for ideals is an established operation, also present in PARI \cite{PARI}. The constructive proof above gives a particularly simple reusable coordinate representation. Replace each $B_j$ by its largest ideal root $A_j$, so
$\gcd_{\mathfrak p\mid A_j}v_{\mathfrak p}(A_j)=1$. Every circuit over these atoms has integer coordinates in the same basis. Products and quotients add and subtract coordinates, gcd and lcm take minima and maxima, and a $q$-th root exists exactly when $q$ divides every coordinate. Binary powers multiply the coordinates. Norms are compact products of the explicit $\operatorname{Norm}(A_j)$. All these operations have polynomial bit complexity in the circuit. Fractional quotients allow negative coordinates in this basis.

\begin{theorem}\label{thm:gcdclosure}
Let $\gamma$ and its excluded support $R_0$ be as in Corollary~\ref{cor:ideal}. Given binary indices $n_1,\ldots,n_m$, put
\[
 L=\operatorname{lcm}(n_1,\ldots,n_m),\qquad
 G=\{\gcd(n_i:i\in S):\varnothing\ne S\subseteq[m]\}.
\]
By $\HH$, the full normalized prime-ideal valuation support of
$(\gamma^{n_i}-1)_i$, outside $R_0L$, is computable in time polynomial in the input and $|G|$. It consists of some of the vectors
$b_d=(\mathbf1_{d\mid n_i})_i$, $d\in G$. Every $d$ above the effective polynomial cutoff of Theorem~\ref{thm:field}, with the enlarged support, occurs with a simple witness.
\end{theorem}
\begin{proof}
At a good prime ideal let $r$ be the residue order of $\gamma$. Since its residue characteristic does not divide $L$, all positive orders of $\gamma^{n_i}-1$ equal the same $e_{\mathfrak p}$. Let $d$ be the gcd of the indices divisible by $r$. Then $r\mid n_i$ if and only if $d\mid n_i$, so its row is $e_{\mathfrak p}b_d$. A primitive simple prime at rank $d$ gives the converse for large $d$.

For small $c\in G$, form the good part $A_c=(\gamma^c-1)$. Define
\[
 J_d=A_d\big/\operatorname{lcm}_{\substack{c\in G\\c\mid d,\ c<d}}A_c.
\]
A prime survives precisely at the least $d\in G$ divisible by its residue order. These $J_d$ are integral, pairwise coprime, and decide exactly which small directions occur. All their indices are polynomially bounded. Gcd refinement and Proposition~\ref{prop:idealroot} also determine the gcd of multiplicities on each direction. Construct $G$ incrementally by inserting $n$ and $\gcd(n,g)$ for every existing $g$.
\end{proof}

If the divisibility poset of the input indices has width $w$, every subset gcd is the gcd of an antichain of size at most $w$. Hence $|G|\le\sum_{j=1}^w\binom mj$, giving polynomial time at fixed width. The deletion of primes dividing $L$ is part of this stronger support theorem; the earlier lattice theorem has its own smaller exclusion.

Every finite intersection system also occurs unconditionally. Given subsets $S_1,\ldots,S_t\subseteq[m]$, take the canonical primes $q_0,\ldots,q_t$ from Section~\ref{sec:span}, put $N=\prod q_j$ and
$n_i=q_0\prod_{j:i\in S_j}q_j$. For either Fibonacci or Mersenne values, the normalized valuation support of $(V_N,V_{n_1},\ldots,V_{n_m})$ is
\[
 \{(1,\mathbf1_S):S=\bigcap_{j\in J}S_j,\ J\subseteq[t]\}.
\]
The empty intersection is $[m]$. The rank rule proves containment, and \cite{BHV} at rank $q_0\prod_{j\in J}q_j$ realizes every direction. On divisors containing either all or none of each prime-power block, gcd, lcm and quotient by the baseline implement intersection, union and complement.

\begin{theorem}\label{thm:elements}
For an algebraic nontorsion $\gamma$, arbitrary binary indices $n_i$, explicit nonzero auxiliary elements $\beta_j\in K=\Q(\gamma)$, signed binary exponent matrices and a binary modulus $q$, all simultaneous affine tests and counts of \emph{element} $q$-th powers of
\[
 \prod_i(\gamma^{n_i}-1)^{e_i}\prod_j\beta_j^{b_j}
\]
have deterministic classical polynomial-time algorithms for every fixed number field $K$, and bounded-error quantum polynomial-time algorithms when $K$ varies. A successful test can return a compact root.
\end{theorem}
\begin{proof}
Choose positive integers $d_j$ such that $a_j=d_j\beta_j$ is integral. Add every $d_j$ and $|\operatorname{Norm}(a_j)|$ to the excluded support. This avoids cancellation of support in the norm of a fractional element. Merge equal indices, then separate the polynomially bounded initial indices from the large suffix supplied by Theorem~\ref{thm:field}.

If the product is a $q$-th power, the largest index with exponent nonzero modulo $q$ is exposed by its simple primitive ideal row. All earlier terms and all auxiliaries are units there, while later exponents vanish modulo $q$. This is a contradiction. Thus every suffix exponent is divisible by $q$. Their product is then a literal field-element $q$-th power, removable without any class-group or unit correction. The remaining atoms have polynomial explicit size.

For variable $K$, quantum factorization supplies the prime ideal support $S$ of the explicit atoms. The S-unit algorithm of Biasse and Song \cite{BS} gives a compact basis
\[
 \mathcal O_{K,S}^{\times}
 =\langle\zeta\rangle\times\langle\varepsilon_1,\ldots,\varepsilon_r\rangle,
 \qquad\operatorname{ord}\zeta=w.
\]
Recover the free coordinates of each atom by solving the real logarithm system and rounding. Polynomial precision suffices from the explicit lower bound on the shortest nonzero logarithm vector and the compact basis bounds in \cite[Sections 7.3 and 8.1]{BS}. The remaining torsion coordinate is found at one complex embedding; $w\le2[K:\Q]^2$ bounds its separation. An S-unit is a $q$-th power in $K$ exactly when its free coordinates are divisible by $q$ and its torsion coordinate is divisible by $\gcd(q,w)$. Any root in $K$ remains an S-unit. Normal forms give all affine counts and compact roots.

For fixed $K$, precompute its class group, units and the finite list of ramified primes. Lattice reduction sends every integral ideal $I$ to $J=(\alpha)I^{-1}$ with $\operatorname{Norm}(J)\le C_K$. A fixed finite table of these bounded-norm ideals gives its class and a generator whenever it is principal. This supplies class labels and principal generators in polynomial time for variable ideals.

Refine the atom ideals into a primitive coprime basis, treating the fixed ramified primes separately. If their classes are $c_j$, form the kernel of $\Z^s\to\operatorname{Cl}(K)$, $e\mapsto\sum e_jc_j$. Its index is at most the field constant $h_K$, so its Hermite basis has bounded entries. The corresponding principal ideal generators have polynomial size. Together with the fixed units and roots of unity they give coordinates for the group of elements whose ideals lie in this primitive basis subgroup. This group is closed under roots that exist in $K$, because the ideal orders on each basis factor have gcd one. The same free and torsion congruences therefore decide element powers. Combining these equations with the suffix congruences proves the theorem.
\end{proof}

The same ideal calculations apply in both cases. Passing from
ideals to elements uses the fixed class table when $K$ is fixed
and the $S$-unit computation when the field varies.

\section{Completing square and fourth-power relations}\label{sec:dyadic}

For a list of rational numbers, the order rows in
Section~\ref{sec:rows} determine which products are powers.
We now allow entries involving real roots of odd order. The
field in which a root is sought matters. For example, adjoining
$\sqrt[3]2$ changes the cube test on a list consisting of the single
rational number $2$.

Let $K$ be the field generated over $\Q(T_1,\ldots,T_n)$ by all
gates of a circuit with rational constants, arithmetic, division
and real radicals of odd orders dividing an odd integer $D$.
The parameters are algebraically independent in an ordered field.
Take nonzero outputs $y_1,\ldots,y_m$ and write $y^a=\prod_i y_i^{a_i}$.
For $q=\ell^k$, where $\ell$ is prime and $k\ge1$, put $R=\Z/q\Z$ and
\[
 L_q=\{a\in R^m:y^a\in K^{\times q}\},\qquad
 L'_q=\{a\in R^m:y^a\in\{\pm1\}\langle2^{q/2}\rangle K^{\times q}\}
 \quad(\ell=2\text{ in }L'_q).
\]
Both conditions are independent of the integer representatives.
Orthogonality refers to the dot product over $R$. We use the
extended Riemann hypothesis for Dedekind zeta functions, denoted
by (D), from~\cite[Theorem~1.1]{Dedekind}.

\begin{lemma}\label{lem:character}
Under (D), for $\ell\nmid D$ one can compute $L_q^\perp$ if $\ell$
is odd and $(L'_q)^\perp$ if $\ell=2$, with error at most $2^{-\lambda}$
in time polynomial in the description length, $\ell,k$ and $\lambda$.
Every row obtained belongs to the indicated module. If its cardinality
is given, recovery has zero error in expected polynomial time.
\end{lemma}

\begin{proof}
At primes with $p\nmid D$ and $(D,p-1)=1$, the radical equations of
the circuit have unique solutions in $\F_p$. A character of order
$q$ at such a prime gives a row on the outputs. The difficulty is
to detect a missing relation when many of the equations defining
the field are redundant. We count the reductions of one additional
root over the chosen field.

\smallskip\noindent\emph{Reduction at one place.}
If $\alpha^d\in F$ with $F$ ordered and $\alpha$ real, $d$ odd,
then the minimal polynomial is $X^e-\alpha^e$ for some $e\mid d$.
Indeed the product of the conjugates is $\alpha^e$ times a real
$d$th root of unity, hence $\alpha^e\in F$ for $e=[F(\alpha):F]$.
The least positive exponent giving an element of $F$ divides $d$
and is at least $e$. Splitting the tower into prime steps also
shows that each degree is unchanged by adjoining roots of unity.
A nontrivial step of odd prime degree is not normal, whereas every
intermediate extension of an abelian cyclotomic extension is normal.

For $t\in\F_p^n$ substitute $T_i=\widetilde t_i+u_i$ with integral
lifts and successive Laurent variables. Adjoin compatible
$D^a$th roots of $p$ over $\Q_p$ and allow powers of $D$ in the
denominators of the Laurent exponents at each stage. The residue
field of the composite valuation is $\F_p$. Hensel's lemma on units,
followed at each Laurent stage by extraction of the leading monomial
and the binomial series, gives a unique $d$th root for $d\mid D$.
The minimal binomial above therefore extends the embedding through
the tower. Whenever the divisions succeed, the computed residues
are the residues at one place of $K$. A root in $K$ of any unit
is itself a unit, even if the circuit does not contain that root.

\smallskip\noindent\emph{Counting the extra roots.}
For odd $\ell$ take $a\notin L_q$, put $b=y^a$ and choose the largest
$j<k$ such that $b=r^{\ell^j}$ in $K$. Then $J=K(w)$ with
$w^\ell=r$ has degree $\ell$ over $K$. Select primes in the class
\[
 p\equiv1\pmod q,\qquad p\equiv-1\pmod D .
\]
If $b$ reduces to a $q$th power at a point where the outputs are
units, $r$ reduces to an $\ell$th power. Thus one such reduction
of $K$ gives $\ell$ distinct values of $w$. This counts roots
without computing $j$ or $r$.

Here is the estimate, also for the degrees $h=2,4$ needed below.
Let $h=[J:K]$, let $C$ be the algebraic constant field of $J$ and
let $r_C(p)$ count its degree-one primes above $p$. If necessary
adjoin one unused parameter. Choose an integral primitive element
$\theta$ of $J/\Q(T)$ by taking a linear combination of the integral
radical generators with nonzero last coefficient. Let $F(T,X)$ be
its monic minimal polynomial. Its geometric irreducible factors are
indexed by the embeddings of $C$, since $J/C$ is regular. Away from
bad primes and the discriminant locus, the $h$ choices of the last
root give $h$ distinct points of $F(t,X)=0$. Each lies on a unique
Frobenius-fixed factor. By the affine hypersurface bound
\cite[Theorem~1.4]{Slavov}, a factor of degree $d$ contributes at most
\[
 p^n+(d-1)(d-2)p^{n-1/2}+5p^{n-1}\qquad(p>15d^{13/3}).
\]
Consequently the fraction of false positives at $p$ is at most
$(1+o(1))r_C(p)/h$, apart from excluded points.

For the progression $\alpha$ above put $M=Dq$, $E=\Q(\zeta_M)$,
$G=\operatorname{Gal}(CE/C)$. More generally we use the same
argument when $\alpha$ fixes $C\cap E$. Write $r_A$ for the
degree-one count of a number field $A$. If $\alpha$ has order two,
then at unramified primes
\[
 r_C(p)\mathbf1_{p\equiv\alpha\bmod M}
 =\frac{2r_{(CE)^{\langle\alpha\rangle}}(p)-r_{CE}(p)}{|G|}.
\]
Indeed each degree-one prime of $C$ splits completely in the fixed
field precisely for Frobenius $1$ or $\alpha$. For $\alpha=1$ use
$r_{CE}(p)/|G|$ alone. The prime ideal theorem under (D)
\cite[Corollary~1.2]{GM} now gives, over primes in this class in
$(X,2X]$,
\[
 \frac{\sum_p r_C(p)\log p}{\sum_p\log p}
       =[C\cap E:\Q]+o(1).
\]
For odd $\ell$ this degree is one by the odd tower argument, so
a missing direction is detected with probability bounded below.

\smallskip\noindent\emph{Uniformity in the circuit.}
Let $s\ge10$ bound the length after including $y^a$ with
$0\le a_i<q$ and the equation $w^{\ell^{j+1}}=b$.
The same bounds apply to $w^{2^{j+i}}=b$, $i=1,2$, below.
An integral presentation replaces $(A/B)^{1/d}$ by $W/B$ where
$W^d=AB^{d-1}$. Before selecting a branch the resulting algebra is
free of rank at most $2^{s^2}$ over $\Z[T]$. Each right side in the
preceding generators has degree and logarithmic coefficient norm
at most $2^{4s^2}$ by cross multiplication. Reducing a monomial of
degree $b_0$ at one step multiplies its degree by at most
$1+2^{4s^2}$ and adds at most $b_0 2^{4s^2}$ to its logarithmic
norm. Taking the multiplication determinant after at most $s$ steps
bounds degrees and logarithmic norms by $A=2^{100s^4}$.
Avoiding at most $2^{2s^2}$ hyperplanes suffices to choose
$\theta$ with $4s^2$-bit coefficients. For a nonzero gate numerator,
remove powers of $X$ from its multiplication polynomial. Its
nonzero constant term excludes the zeros of that numerator.

Monic factors have integral coefficients over the algebraic integers.
Substituting powers of a single variable with exponents
$1,A+1,\ldots,(A+1)^n$ in the parameters and $(A+1)^{n+1}$
in $X$ preserves the coefficients and monicity. The univariate
root bound gives logarithmic norms at most $2^{1000s^6}$ at every
embedding. The coefficients of a geometric factor generate $C$,
since its conjugates correspond to the distinct embeddings of $C$.
Separating their images by an integral linear combination and then
adding a small integer multiple of $\zeta_M$ gives a primitive
element for $CE$. Its power-basis discriminant bounds
$\log|\Delta_{CE}|$ by $2^{3000s^6}$, also bounding the logarithmic
discriminants of the subfields used above.

For a geometric factor $f$ in variables $Z=(T,X)$, impose closedness
on $\sum_i G_i\,dZ_i/f$, $\deg G_i<\deg f$, clearing $f^2$.
In characteristic zero its kernel is spanned by $df/f$. Indeed,
at the generic point take $f$ as one local coordinate. For a form
$a\,df/f+\sum b_i\,dZ_i/f$ in the resulting coordinates,
closedness gives $f\partial_f b_i-b_i=f\partial_i a$. Thus $f\mid b_i$
in the local ring, and the residue of $a$ has zero differential,
hence is constant. Subtract this multiple of $df/f$ and use the
degree bound. Preserve a maximal nonzero minor, the degree and a
nonzero coefficient of the $X$-discriminant of $F$. In characteristic
greater than $A$ a splitting would now give two independent logarithmic
differentials, a contradiction. The system has size at most
$(s+2)(2A+2)^{s+2}$. Determinants and field norms therefore exclude
fewer than $2^{10^4s^8}$ primes, including the contents of the
gate tests. At every other prime the excluded fraction of parameters
is at most $2^{10^4s^8}/p$ by polynomial root counting.

Take $X=2^{10^6s^{10}}$. The error for a field $F_0$ in the prime
ideal theorem is
\[
 O\bigl(\sqrt X\log X\,
   (\log|\Delta_{F_0}|+[F_0:\Q]\log X)\bigr).
\]
Higher powers and residue degrees contribute
$O([F_0:\Q]\sqrt X\log X)$. The preceding bounds make these errors,
even after multiplication by $\varphi(M)$, negligible compared with
$X$. The same holds for the exclusions. Replacing the logarithmic
weights by uniform weights costs at most $\log(2X)/\log X$.

\smallskip\noindent\emph{The prime two.}
Put $N=2^{\max(3,k+1)}$, $M=DN$ and now require $p\equiv1\bmod N$.
Such characters kill $-1$ and $2^{q/2}$. For $a\notin L'_q$ take
$b=\pm y^a>0$ and $b=r^{2^j}$ with $r>0$ and $j$ maximal.
If $\sqrt r\notin KE$, take $J=K(\sqrt r)$ and impose
$p\equiv-1\bmod D$. Here $C\cap E=\Q$, since a larger intersection
would put $J$ in $KE$. The estimate just proved gives two roots
against mean one.

Otherwise disjointness gives $r=d u^2$ with $d>1$ positive squarefree
supported on $2D$. If $d$ has an odd prime factor, sample instead
among $p\equiv1\bmod N$ and require $(p-1,D)=1$. Among reduced
classes modulo $D$ the fraction retained is
\[
 \prod_{s'\mid D,\ s'\ {\rm prime}}(1-1/(s'-1))
 \ \ge\ (1+\omega(D))^{-1}.
\]
This follows by ordering the odd primes and telescoping.
Their residues remain independent, with mean Legendre symbol
$-1/(s'-2)$ at $s'$. By reciprocity at least a third of the
retained classes have $(d/p)=-1$. The prime counts are uniform
here by the Dirichlet consequence of (D) at the same scale.

Finally, if $r=2u^2$ then $j+2\le k$ by the definition of $L'_q$.
Take $J=K(w)$, $w^4=r$, $w>0$. The norm of $w^2$ from $K(\sqrt2)$
is $-2u^2$, so $[J:K]=4$. This extension has nonreal conjugates
and cannot lie in $KE$. Hence $C\cap E=\Q(\sqrt2)$.
The class $p\equiv-1\bmod D$, $p\equiv1\bmod N$ fixes this
intersection. A false positive gives four roots against mean two.

\smallskip\noindent\emph{Recovering the module.}
Sample progression candidates, testing primality and discarding
failed divisions and zero outputs. In the even case use the two
sampling rules with equal probability. Evaluate a character of
order $q$ on the outputs. In the cyclic group of $q$th roots of
unity, choosing a random generator succeeds with probability
$1-1/\ell$ per trial. Each character coordinate takes $k$ successive
comparisons with a table of $\ell$ roots, one digit at a time.
This accounts for the dependence on the numerical prime $\ell$.

If the span of the rows is proper, perfect duality over $R$ gives
an exponent vector it annihilates outside the prescribed kernel.
The bounds above detect this vector with probability
$\gg ((1+\log(2D))\log X)^{-1}$ per candidate, including primality.
Each strict increase multiplies the order by at least $\ell$, so
there are at most $mk$ increases. For each increase allow
$O((1+\log(2D))\log X\,(\lambda+\log(mk+2)))$ trials and apply
the union bound. If the final order is known, stop upon reaching it.
\end{proof}

The missing dyadic information is confined to a sign and one
possible class of order two. For squares and fourth powers both
can be distinguished at odd primes.

\begin{proposition}\label{prop:dyadic}
Under (D), arbitrary odd-radical circuits admit the full square and fourth-power relation modules without given signs or dyadic valuations. For every $q=2^k$, a known absolute-power relation module can be completed to genuine powers by one additional finite character row.
\end{proposition}
\begin{proof}
At a valid place above $p\equiv5\pmod8$, $p\equiv-1\pmod D$, a quadratic character kills $-1$ and detects $2$. It completes the absolute square module. For fourth powers, use a quartic row $c$ at such a prime and a quadratic row $d$ at $r\equiv3\pmod4$, $r\equiv-1\pmod D$. The row
$c-2d\pmod4$ kills $-1$ and fourth powers, and has odd value on $2$, hence value two on $4$. It removes the unique possible missing fourth-power class.

For genuine $q$-th powers, choose a valid source prime
$p\equiv1+q\pmod{2q}$, $p\equiv-1\pmod D$, and a character of full order $q$. It has value $q/2$ on $-1$. On the already computed absolute-power subgroup it therefore distinguishes exactly the two signs. The place construction and progression estimates in Lemma~\ref{lem:character} apply in these classes as well. This determines the sign on the constrained relation subgroup without deciding the sign of every arbitrary circuit output.
\end{proof}

The endpoint is exact. For $k\ge3$, the number $2^{2^{k-1}}$ is a $2^k$-th power in every odd $\Q_p$, and is positive, but is not a $2^k$-th power in $\Q$. If $v_2(p-1)<k$ its exponent removes the residue obstruction; otherwise $p\equiv1\pmod8$ and two is already a square. The root then lifts on $1+p\Z_p$. This is the Wang obstruction. A dyadic row is still required for unrestricted higher powers.

In Section~\ref{sec:span} all the Mersenne terms are odd, and all Fibonacci indices are prime to three, so the Fibonacci terms are odd as well. The fixed Lucas values in the next section are odd for the same reason. Their complete products and gcd operands have zero dyadic row. Thus the dyadic procedure is exact at every $2^k$ on these families. Together with the odd-prime procedure, it evaluates all specified prime-power affine power counts under (D). The deterministic integral-lattice routes under $\HH$ remain stronger for the particular families where they apply.

Composing Theorem~\ref{thm:affine} with Lemma~\ref{lem:character} and Proposition~\ref{prop:dyadic} gives the corresponding generic function-field counts under $(\HH,\mathrm D)$. The running time for an odd prime $\ell$ is polynomial in $\ell$ itself.

\section{One compact Lucas gcd for counts, histograms and moments}\label{sec:receiver}

We now encode the count using one fixed recurrence. Both arguments of the gcd are products, and the proof is independent of $\HH$ and (D). Let $L_n=F_{n-1}+F_{n+1}$ be the ordinary Lucas numbers.

\begin{theorem}\label{thm:fixedreceiver}
From any Boolean verifier one can construct, in deterministic polynomial time, two division-free products of ordinary Lucas numbers at binary indices such that the bit length of their gcd determines the accepting count by polynomial-time arithmetic. An approximation to the gcd within a fixed multiplicative factor also suffices. The same holds with values $2^n+1$.

One observation can also determine the complete histogram of a verifier's output in a polynomial numerical range, or its first $r$ moments with complexity polynomial in $r$ and the binary output bound. All source constants are computed from the verifier, without the requested count.
\end{theorem}

\begin{proof}
Convert the verifier parsimoniously to a 3-CNF with $n$ variables and $m$ clauses. Choose odd pairwise coprime integers $N_i\ge5$, each coprime to three, and let $M=\prod N_i$. Choose a power of two $A\ge64$ with
\[
 A>4\max N_i,\qquad
 A\ge16\bigl(\operatorname{bits}(M)+\operatorname{bits}(m+1)+2\bigr).
\]
For odd $j\mid M$, set $B_j=L_{Aj/2}$, $B=B_M$. Equivalently
$B_j=F_{Aj}/F_{Aj/2}=\alpha^{Aj/2}+\beta^{Aj/2}$, with the fixed Fibonacci roots $\alpha=(1+\sqrt5)/2$, $\beta=(1-\sqrt5)/2$. For the parallel construction use $B_j=2^{Aj/2}+1$ and $(\alpha,\beta)=(2,1)$.

The cyclotomic integers $P_d=\Phi_{Ad}(\alpha,\beta)$, $d\mid M$, are pairwise coprime and
$B_j=\prod_{d\mid j}P_d$. Indeed a prime dividing $B$ has rank $Ad$ for some $d\mid M$. It is odd, and a prime dividing $M$ would have rank at most $p+1<A$, a contradiction. Away from $AM$, different cyclotomic indices cannot share a prime. Positivity and the fact that each $P_d>1$ follow from the size estimate below.

Define $x_i(d)=\mathbf1_{\gcd(d,N_i)=1}$ and
$C_J=B_{M/\prod_{i\in J}N_i}$. At every prime of $P_d$,
\[
 \frac{v_p(C_J)}{v_p(B)}=\prod_{i\in J}x_i(d).
 \tag{24}\label{eq:word}
\]
Each $C_J$ is therefore a unitary divisor of $B$, containing either all or none of each prime-power block.

Put $c=(A/2)\log_2\alpha>22$. Since $|\beta/\alpha|\le1/2$, cyclotomic inversion gives, uniformly over subsets of the divisors of $M$,
\[
 \left|\log_2\prod_{d\in T}P_d-c\sum_{d\in T}\varphi(d)\right|
 \le\frac{4M^2}{\log2}\,2^{-A/2}<\frac1{64}.
 \tag{25}\label{eq:blockmass}
\]
For completeness each factor error is at most $4\tau(d)2^{-A/2}$ in natural logarithms, obtained from
$\log(1-z^{Ae})-\log(1-z^{Ae/2})$, $z=\beta/\alpha$; sum
$\sum_{d\mid M}\tau(d)\le M^2$.
The main term of every factor exceeds $22$ binary units, proving $P_d>1$. Moreover
\[
 \sum_{d:x(d)=x}\varphi(d)=\prod_{i:x_i=0}(N_i-1)=w(x).
\]
Thus a unitary divisor selecting words in $S$ has logarithm within $1/64$ of $cW_S$, where $W_S=\sum_{x\in S}w(x)$. Its bit length $b(D)=\lfloor\log_2D\rfloor+1$, with $b(1)=1$, recovers $W_S$ by nearest-integer rounding of $b(D)/c$.

For a clause let $X$ index its negative literals and $Y$ its positive literals. Its violation divisor is
\[
 V_{X,Y}=\prod_{S\subseteq Y}C_{X\cup S}^{(-1)^{|S|}}.
\]
Equation~\eqref{eq:word} makes this an integer unitary divisor, with normalized order exactly the clause's zero-one violation indicator. Multiply the clause expressions and collect positive and negative factors as $F=U_0/V_0$. Both $U_0,V_0$ are division-free products of at most $8m$ fixed-recurrence values, and $F$ is integral. Then
\[
 G=\gcd(BV_0,U_0)=V_0\gcd(B,F).
\]
Let $H_0=\sum M/\prod_{i\in J}N_i$ over the factors $C_J$ of $V_0$, with multiplicities. The error in
$\log_2G-c(H_0+W_{\rm bad})$ is at most
$(4M^2+8m)2^{-A/2}/\log2<1/64$. Consequently
\[
 \boxed{W_{\rm sat}
       =M+H_0-\operatorname{nint}\!\left(\frac{b(G)}c\right).}
 \tag{26}\label{eq:gcddecode}
\]
An additive error one in the logarithm still fits the rounding margin. Approximating $c$ to absolute error $1/[16(M+H_0+1)]$ takes polynomially many bits. In the Mersenne version $c=A/2$ is an integer.

To choose independent residue weights, let $Q=3^\kappa$, $\kappa\ge1$, and let $z_i\in[0,Q)$ avoid $2$ modulo three. Set
\[
 a_i=z_i+iQ,\quad
 R=2\prod_{i<j}|a_i-a_j|_{3'},\quad
 T=R(R^{-1}\bmod Q),\qquad N_i=1+Ta_i,
\]
where $|u|_{3'}$ removes the power of three. The $a_i$ are distinct. If a prime divides $N_i,N_j$, it divides $a_i-a_j$ but not $T$, contradicting the definition of $R$ unless it is three; the specified residues exclude three as well. Hence the $N_i$ are odd, pairwise coprime, and $N_i-1\equiv z_i\pmod Q$. All their bit lengths are polynomial. The decoded residue is
\[
 W_{\rm sat}\equiv
 \sum_{x\models F}\prod_{i:x_i=0}z_i\pmod Q.
 \tag{27}\label{eq:activities}
\]
Setting all $z_i=1$ and $Q>2^w$, for $w$ original witness bits, recovers the accepting count.

For an output $0\le f<2^t$, introduce its complemented output-bit variables $y_j=1-f_j$. Take $b=3^\ell>2^w$, $Q=b^{2^t}$, and give $y_j$ activity $b^{2^j}$; all other activities are one. Equation~\eqref{eq:activities} becomes
\[
 W_{\rm sat}\bmod Q=\sum_{h=0}^{2^t-1}
       \#\{x\text{ accepted}:f(x)=h\}\,b^h.
\]
Its digits have no carries. The source and output costs are polynomial in the numerical range.

For moments, take instead
$b=3^\ell>2^w(H+1)^r$, $Q=b^{r+1}$ and activity
$(1+b)^{2^j}\bmod Q$ on $y_j$. This gives
\[
 W_{\rm sat}\bmod Q=\sum_{j=0}^r
       \left(\sum_{x\ {\rm accepted}}\binom{f(x)}j\right)b^j.
 \tag{28}\label{eq:packedmom}
\]
Each coefficient is smaller than $b$. Stirling conversion recovers ordinary moments, and
$\log Q=O((r+1)(w+r\log(H+1)+1))$. This proves the binary-range claim.
\end{proof}

The source size is explicit. With $\beta=\log_2Q+\log_2(n+1)$, the elementary residue construction gives $\log N_i=O(n^2\beta)$ and $\log M=O(n^3\beta)$. Binary recurrence powering gives gcd input circuits of size
$O(m(n^3\beta+\log\log(m+2)))$.
Their values may have exponentially many bits, but the requested bit length itself has polynomial bit length. The remaining problem is to compute that length from the two products.

\note{Shorter prescribed indices}
A deterministic search gives
$\log N_i=O(\beta)$ and $\log M=O(n\beta)$.
Given the preceding product $P$, take the first odd $a_i\ge5$ in the prescribed residue class modulo $Q$ and test $a_i+2Qt$ until it is coprime to $P$. Since $\gcd(2Q,P)=1$, these forbidden residues are a translate of the ordinary divisibility classes. Iwaniec's uniform Jacobsthal bound \cite{Iw} gives at most
$O(\omega(P)^2\log^2(2\omega(P)))=O(\log^2(2P))$ trials.
Induction gives the stated bit lengths and $O(n^3\beta^2)$ gcd tests, without factoring $P$. The recurrence-product circuits now have
$O((m+1)(n\beta+\log\log(m+2)))$ gates. The elementary closed formula remains available.

The bound of OpenAI for Jacobsthal's function \cite{Jac} states the sharper trial bound
$O(\omega(P)^2/(\log\log(3\omega(P)))^2)$.
This improves the trial count independently of $\HH$. For example,
for the first four binomial moments with output bound $10^{12}+7$,
a modulus of $817$ bits and forty indices, the search took $81$ gcd
tests. The longest index had $820$ bits compared with $512735$ for
the elementary construction.

\begin{corollary}\label{cor:sparsehist}
Let an accepted integer output lie in $[0,H]$, with at most $2^w$ witnesses. If its support has size $d\le k$, the $2k$ moments
$\mu_0,\ldots,\mu_{2k-1}$ determine every output value and its positive integer fiber count in polynomial bit time in $k,w,\log(H+1)$. Without a promised bound, the additional moment $\mu_{2k}$ certifies whether $d\le k$. Doubling $k$ gives recovery in time polynomial in the actual support size, using $O(\log(d+2))$ of the compiled gcd observations.
\end{corollary}
\begin{proof}
Write $\mu_j=\sum_h n_hh^j$ with $n_h>0$ on the support. The Hankel matrix
$H_s=(\mu_{i+j})_{0\le i,j\le s}$ has the factorization
$V\operatorname{diag}(n_h)V^{\mathsf T}$. Vandermonde independence and positivity give
$\operatorname{rank}H_s=\min(s+1,d)$.
With $d\le k$, solve
\[
 \sum_{j=0}^{d-1}a_j\mu_{i+j}=-\mu_{i+d},\qquad 0\le i<d.
\]
The matrix $H_{d-1}$ is positive definite. Its solution gives
$P(X)=X^d+\sum_{j<d}a_jX^j=\prod_{h:n_h>0}(X-h)$:
the equations and the square Vandermonde matrix force $P(h)=0$ for every support point. Sturm isolation at half-integers recovers the integer roots with $O(d\log(H+2))$ interval splits. A Vandermonde solve gives the counts.

The moments have $O(w+k\log(H+1))$ bits and the coefficients of $P$ have $O(d\log(H+1)+d)$ bits. Exact linear algebra and normalized polynomial root isolation have polynomial bit cost. Without the promise, $\operatorname{rank}H_k<k+1$ certifies $d=\operatorname{rank}H_k$; full rank gives the lower bound $d\ge k+1$. The empty support is detected by $\mu_0=0$. Theorem~\ref{thm:fixedreceiver} encodes the required moments in one gcd at each trial order.
\end{proof}

For example, put $u=10^{12}+7$ and $v=10^{12}+14$.
For the histogram with masses $1,1,2$ at $0,u,v$, respectively,
the moments are $\mu_0=4$ and $\mu_j=u^j+2v^j$ for $j>0$.
The first six give the annihilating polynomial $X(X-u)(X-v)$
under the support bound three. The seventh certifies the bound by
$\operatorname{rank}H_3=3$. Bisection at half-integers takes $80$
splits in this example.

\note{Independent sets}
For independent sets, each clause is $\neg x_i\vee\neg x_j$, so $V_0=1$ and the single gcd is
\[
 \gcd\left(L_{AM/2},
          \prod_{\{i,j\}\in E}L_{AM/(2N_iN_j)}\right).
\]
All displayed exponents in the second product can be one. For a sparse nonnegative integer observable $s(x)$, the three neighboring gcds from Theorem~\ref{thm:ratio} select its individual level sets. Formula~\eqref{eq:blockmass} now measures their weighted cardinalities, and activity reduction recovers their ordinary cardinalities.

A specified finite list of joint nonnegative binomial moments also fits one observation. Introduce a selector $j$, let $g_j$ be its requested observable, and choose $b$ above every summed coefficient bound. A verifier outputting $b^j g_j$ has first moment
$\sum_j b^j\sum_{\mathrm{accept}}g_j$.
Its digits return the complete request list, with polynomial binary length in that list and its coefficient bounds.

\subsection{Evaluation at bounded width}

For activities $z_i$, and a sparse multilinear statistic
$s(x)=\sum_Ja_J\prod_{i\in J}x_i$, work in the algebra $X_i^2=X_i$. Let
$\Lambda(X_J)=\prod_{i\notin J}(1+z_i)$. Then
\[
 \sum_x\left(\prod_{i:x_i=0}z_i\right)y^{s(x)}
 =\Lambda\left(\prod_J[1+(y^{a_J}-1)X_J]\right).
 \tag{29}\label{eq:idempotent}
\]
Multiplication of masks is union. A dictionary calculation therefore costs polynomial time in the size of the interaction union closure and in the output exponent span. Negative coefficients and signed activities are allowed. A variable can be summed immediately after its final interaction. The resulting cost is exponential only in the number of simultaneously active variables, with the reported coefficient-support cost.

To compute only the first $r$ moments, substitute $y=1+t$ and truncate modulo $t^{r+1}$. The factors are
$1+X_J\sum_{j=1}^r\binom{a_J}jt^j$.
Now the cost charges $r$ and the binary coefficient lengths instead of the numerical exponent span. With last-use elimination this gives the corresponding width algorithm for moments.

The implementation computes the entire $65$-bin histogram of $64$ independent Boolean variables with frontier width one and $6240$ coefficient updates. It also computes the first four binomial moments of all $64$-bit integers with width one and $625$ updates, agreeing with
$\sum_{h=0}^{2^{64}-1}\binom hj=\binom{2^{64}}{j+1}$.
These calculations evaluate the weighted counts in
Theorem~\ref{thm:fixedreceiver} directly when the width is bounded.

\section{Valuation rows and the size of a gcd}\label{sec:remaining}

The lattice of valuation rows determines all affine power tests.
How much of the size of a gcd does it determine?

For example the pairs $(B,W)=(15,75)$ and $(15,45)$ have the same valuation rows as an unordered set, namely $(1,1),(1,2)$, hence the same integral lattice and every power-relation module. Their gcds with $B^2$ are $75$ and $45$. The magnitude also uses which logarithmic prime weight belongs to each direction. In general,
\[
 \log\gcd(W,B^k)=
 \sum_{p\mid B}v_p(B)\log p\,
        \min\!\left(k,\frac{v_p(W)}{v_p(B)}\right).
\]
Thus the weights $v_p(B)\log p$ must remain attached to their
directions. The same distinction occurs in Corollary~\ref{cor:sparsehist}.
The Hankel matrix uses weighted moments, whereas the incidence vectors
alone give only the possible support. A trace calculation of a rank
likewise uses the eigenvalues with their multiplicities.

\note{An open question}
Can the bit length of the single gcd in Theorem~\ref{thm:fixedreceiver} be computed in time polynomial in the binary description of its two products of Lucas numbers? A positive answer would put Boolean counting in deterministic polynomial time and imply $\mathsf P=\mathsf{PP}$.

\end{document}